\documentclass[11pt,a4paper]{article}
\usepackage[margin=2.2cm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\usepackage{bookmark}
\usepackage{longtable,booktabs,array,calc}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\allowdisplaybreaks
\hypersetup{pdftitle={Stationary prediction from finite calibration:
obstructions and sharp history rates under interval
catastrophes},pdfauthor={HUANG Man},pdfcreator={Pandoc; Hexagon platform compilation}}
\title{Stationary prediction from finite calibration: obstructions and
sharp history rates under interval catastrophes}
\author{}
\date{}
\begin{document}
\maketitle
\textbf{HUANG Man}\\
Independent Researcher, Shanghai, China\\
Email: huangman@technocentrics.com\\
ORCID: https://orcid.org/0009-0003-3809-5105

\subsection{Abstract}\label{abstract}

Can calibration experiments confined to a fixed spatial diameter
determine stationary block probabilities on larger spatial scales? We
answer this question for a one-dimensional recovery process driven by
independent rows of Poisson interval catastrophes with an unknown
intensity law, under a common small recovery-weighted intensity budget.
For every calibration diameter, two laws have exactly the same complete
local damage-word distributions and deterministic-initial experimental
transcripts, even under arbitrarily many adaptive repetitions, while a
sufficiently large stationary block has probabilities separated by a
positive constant. The pair also matches intensity moments of orders
zero, one and two and the eventual power-law parameters. For the upper
stationary open phase, we then prove that all-open finite-history
approximations converge uniformly over a law class and all finite
targets if and only if the recovery-weighted tails vanish uniformly.
Under a common intensity-moment budget of order \(2+\epsilon\),
\(0<\epsilon\le1\), the worst missing-history error has matching scale
\(\min\{b,B[\max(m_0,T)]^{-\epsilon}\}\), with constants depending only
on a fixed small recovery budget \(b\). Here \(T\) counts retained
physical rows, \(B\) is the moment budget and \(m_0\) the minimum
interval length. The lower bound holds at one fixed site; the upper
bound covers every finite target and the full moment class, including
zero intensity and laws without regular variation. Together, these
results identify the obstruction to local calibration, the exact tail
condition for uniform history approximation, and the sharp deterministic
depth of the all-open truncation.

\textbf{Keywords:} correlated catastrophes; stationary prediction;
partial identification; finite calibration; monotone recovery; history
truncation.

\textbf{Mathematics Subject Classification:} 60K35, 60G55, 62M20.

\subsection{1. Introduction}\label{introduction}

Can experiments confined to a fixed spatial diameter determine a
recovery system's stationary block probabilities on larger spatial
scales, even when the experiments can be repeated arbitrarily many
times? If local calibration leaves an ambiguity, which tail restriction
supports uniform history approximation, and how many physical rows does
that approximation require? Rare long catastrophes make these questions
inseparable: their frequency controls what local experiments observe,
while their recovery time controls their stationary effect.

We study binary states on the integer line. At each discrete time, open
sites propagate to their right neighbours and independent Poisson
intervals remove the resulting open sites. Damage is spatially
correlated and renewed independently across time. Starting with every
site open in the remote past selects the upper stationary open phase;
its complement is the stationary hole field. Our information contract
supplies complete fresh damage words on windows of bounded diameter,
together with recovery readouts from deterministic initial fields whose
causal observations satisfy the same bound. It allows adaptive choices
and arbitrarily many repetitions. Calibration diameter, retained
physical history and observation count are separate resources.

The main results answer the three questions in sequence. First, exact
local word and transcript equality can coexist with a constant gap in
the stationary probability of a sufficiently large block, even after
matching three intensity moments and the eventual power-law parameters
(Theorem 2.1). Second, uniform vanishing of recovery-weighted tails is
equivalent both to uniform single-site history approximation and to
uniform approximation over all finite targets (Theorem 2.2). Third, a
common moment budget yields matching worst-case history errors, with the
lower bound at a fixed site and the upper bound for arbitrary finite
target geometry (Theorem 2.4). Thus the information obstruction, the
class criterion and the quantitative depth bound form one prediction
theory for the selected phase.

The common tail condition controls catastrophe mass at lengths beyond
the calibrated range. Its quantitative moment version converts that
control into a physical-time rate. Stationary flux and a deterministic
checkpoint comparison produce an auxiliary boundary distribution; a
one-source restart then controls the missing past. This route applies
across a common-budget class containing zero intensity, finite support
and laws without regular variation.

Poisson Boolean capacity and covariogram identities describe how
coverage observations encode an interval law {[}LP18, Theorems 17.3,
17.8 and 17.10{]}. Gracar, Korfhage and Mörters construct
three-dimensional rotation-invariant convex-grain models with the same
diameter marginals but different robustness, meaning percolation at
every positive intensity {[}GKM26, Section 3.5{]}. Their ambiguity
concerns dependence between grain diameters. Theorem 2.1 fixes
one-dimensional interval geometry and preserves complete bounded-window
damage laws and experimental transcripts before separating stationary
block probabilities under recovery.

Bayraktar, Lu, Maggioni, Wu and Yang study finite-state cellular
automata on a finite circular graph with conditionally independent site
updates determined by a local transition matrix. They obtain
trajectory-based inference under nonsingularity conditions, exhibit
equal one-site stationary marginals with different joint stationary
laws, and give different transition matrices with the same joint
stationary law {[}BLMWY26, author version v4, Examples 3.3--3.4,
Assumption 4.1 and Theorem 4.4{]}. Here the unknown object is an
unrestricted sequence of interval intensities. The calibration contract
supplies complete joint damage words on bounded windows; the ambiguity
persists even when these word laws are known exactly and the allowed
experiments are repeated arbitrarily many times.

Temporal coupling bounds derive memory loss from transition-kernel
continuity {[}BFG99, CFF02, Theorem 4.3(iv){]}. De Santis, Laxa and
Löcherbach allow unknown past symbols in coupling-from-the-past
algorithms for a specified transition kernel; their lower-envelope
conditions yield almost-sure termination and, under stronger conditions,
integrable backward times {[}DLL25, Section 2.4, Theorems 3--6{]}. Their
unknown symbols represent unresolved past states. Our unknown quantity
is the catastrophe law itself, and Theorems 2.2 and 2.4 characterize
deterministic physical-history approximation uniformly over a class of
such laws.

For spatial systems, finite ancestor clans give stationary sampling and
truncation control {[}FFG02{]}, high-temperature tail conditions give
finite-range approximation of Gibbs measures {[}GLO10, Theorem 1{]}, and
a subcritical Kalikow backward sketch with a uniform positive lower
bound on site clock rates gives exponential coupling from every initial
configuration {[}GGLO13, conditions (5.1)--(5.2), Proposition 1 and
Theorem 3{]}. The present results combine an unknown-law information
contract with an exact class criterion and a matching lower bound; the
time rate is derived from spatial catastrophe moments.

Further comparisons locate the model and its assumptions. In Poisson
hail, spatial job extent and service duration determine workload
stability at small arrival rates {[}FKM18, Theorem 1; MW24, Theorems
1.1--1.2{]}. Here spatial extent and recovery enter a binary phase's
stationary prediction error. The deterministic hole map is a two-state
monotone eroder. Gács and Törmä's dependent-error stability theorem
assumes an exponential bound on every finite simultaneous error set
{[}GT22, Section 2{]}; the polynomially likely long error blocks
admitted here violate that specific hypothesis (Appendix C). Swart,
Szabó and Toninelli obtain Peierls stability bounds for monotone
cellular automata with intrinsic randomness using independent space-time
local-rule choices {[}SST25, (1.7)--(1.8) and Theorems 10--11{]}. Our
interval atoms produce spatially correlated local-rule choices already
in the first update. Recent restriction and correlation bounds treat
continuous-time particle systems with bounded update diameters and
unbounded dependence range, allowing phase coexistence; stationary
spatial mixing is conditioned on rapid convergence from a specified
initial configuration {[}JK26, assumption (R1) and Theorem 2.4{]}. We
derive the physical-history rate directly for this synchronous interval
model.

The positive-phase and interval-insertion arguments are shared with the
author's preprint \emph{An exact moment criterion for survival under
renewed spatial catastrophes} {[}H26a, Version 1, Sections 3 and 5{]},
whose principal results concern survival and stationary dilute density.
The companion preprint \emph{Finite-preparation response under
heavy-tailed catastrophes: exact amplitudes and separation from Poisson
coverage} {[}H26b, Version 1{]} develops compression, checkpoint
comparisons and history estimates uniform over cutoffs of a fixed
regularly varying law. Its Supplement S2.2--S2.3 supplies the one-source
restart, finite-error contraction and remaining-time induction,
including deterministic intensity strings. This paper uses those tools
to establish exact local-law ambiguity, the common-tail equivalence and
matching bounds over varying intensity sequences and all finite targets,
with explicit budget and minimum-length dependence. The appendices
reproduce the model-specific lemmas needed for a self-contained proof.

\subsection{2. Model, information and principal
results}\label{model-information-and-principal-results}

\subsubsection{2.1. Damage, the selected phase and physical
history}\label{damage-the-selected-phase-and-physical-history}

Fix an integer \(m_0\ge2\). For each row \(t\in\mathbb Z\), origin
\(z\in\mathbb Z\) and length \(\ell\ge m_0\), let \(N_{t,z,\ell}\) be
independent Poisson variables of means \(\theta_\ell\ge0\). An atom
covers \([z,z+\ell-1]\cap\mathbb Z\); their union on row \(t\) is
\(D_t\). Assume

\[
w_\ell=\frac{\ell(\ell+1)}2,\qquad
\chi_\theta=\sum_{\ell\ge m_0}w_\ell\theta_\ell\le b,
\qquad 0<b\le\frac1{32}.                                      \tag{2.1}
\]

The point-hit rate \(\lambda_\theta=\sum_\ell\ell\theta_\ell\) is
finite, so every finite observed row word is well defined. Open sets and
hole sets evolve by

\[
O_t=(O_{t-1}\cup(O_{t-1}+1))\setminus D_t,
\qquad H_t=E(H_{t-1})\cup D_t,
\quad E(H)=H\cap(H+1).                                      \tag{2.2}
\]

Starting with \(H_{-T}=\varnothing\), use the same rows for all \(T\)
and let \(T\to\infty\). At each site the hole indicators increase to a
stationary field \(H_\theta\). Thus the selected phase is upper in
open-site order and lower in hole order. Put

\[
p_\theta(C)=\Pr(C\subset H_\theta),\quad p_\theta(\varnothing)=1,
\qquad h_\theta(k)=p_\theta([0,k-1]),\quad u_\theta=1-h_\theta(1).
\]

The all-hole state is another stationary state. Our history bounds
concern the selected phase.

For a finite target \(C\), trace ancestors with the actual
kill-before-expansion update

\[
U_0=C,\qquad U_{s+1}=G_{D_{s+1}}(U_s),\qquad
G_D(C)=(C\setminus D)\cup((C\setminus D)-1).                 \tag{2.3}
\]

Rows are relabelled in reverse chronological order. The probability of a
hole target from an all-open past \(T\) rows ago is

\[
p_{\theta,T}(C)=\Pr_C(U_T=\varnothing).
\]

The missing-history error is

\[
\Delta_\theta^C(T)=p_\theta(C)-p_{\theta,T}(C)\ge0.            \tag{2.4}
\]

An empty target has zero error. Under the zero law, \(p_0(C)=0\) for
nonempty \(C\) and every history error is zero.

\subsubsection{2.2. Calibration contract}\label{calibration-contract}

A fresh damage word is the complete binary vector \(\mathbf1_{D\cap W}\)
on a finite integer interval \(W\). A diameter-\(M\) calibration
supplies its law on every such window with
\(\operatorname{diam}(W)\le M\). The corresponding experimental
information is formalized by an \(M\)-local observation policy. The
policy has an independent random seed and the same measurable decision
rules under every candidate law. Before reading an as-yet-unread
physical row, it selects one containing window \(W\) from its earlier
transcript and seed, then receives the complete damage word on \(W\). It
may use that word for any adaptive readouts, deterministic updates or
deletion arms. All uses of the same physical row must stay within its
selected window; a row shared by several arms is revealed once and
reused. A new physical row has the original fresh-row law independently
of the earlier transcript. The policy may stop adaptively or run
countably many rounds.

Finite recovery experiments from a common deterministic initial field
are included whenever their required row words obey this domain
restriction. For example, reading \([0,W_0]\) through age \(T_0\) uses
row-\(r\) causal sites in \([-T_0+r,W_0]\); \(W_0+T_0\le M\) suffices.
Once the causal words are supplied, choosing among readouts or
preparation arms is measurable postprocessing. A further experiment can
be selected using previous experimental transcripts and fresh rows.
Independent repetitions use disjoint physical rows. Multiple
observations on a shared row remain subject to one union-diameter
budget, rather than one budget per arm or per separately named
subwindow.

The channel supplies binary damage and deterministic-initial recovery
readouts. Primitive atom labels, stationary initial observations and
additional remote pieces of an already revealed row are separate
information. Proposition 3.1 proves exact transcript equality for this
policy class.

Define the recovery-weighted tail

\[
A_\theta(N)=\sum_{\ell\ge N}\theta_\ell
             \frac{(\ell-N+1)(\ell-N+2)}2,\qquad N\ge1.       \tag{2.5}
\]

Lengths below \(m_0\) have zero intensity. We use either a known
nonincreasing envelope

\[
A_\theta(N)\le E_N,\quad E_1=b,\quad 0\le E_N\le b,
\quad E_N\longrightarrow0,                                 \tag{2.6}
\]

or the stronger moment class

\[
\mathcal K_{b,B,\epsilon,m_0}
=\left\{\theta\ge0:\chi_\theta\le b,
                    \sum_\ell\theta_\ell\ell^{2+\epsilon}\le B\right\},
\quad B\ge b,\quad 0<\epsilon\le1.                          \tag{2.7}
\]

The budgets are supplied valid restrictions on the unknown law. A finite
calibration transcript does not certify them.

\subsubsection{2.3. Principal results}\label{principal-results}

\textbf{Theorem 2.1 (exact calibration and nonvanishing stationary
ambiguity).} Fix integers \(M\ge m_0\), \(K\ge1\), a number \(p>3\) and
\(0<b\le1/32\). Put \(c_b=1-e^{-b/48}\). For every \(0<\eta<c_b\), there
exist \(k\ge K\) and two fixed, strictly positive intensity sequences
\(\theta^-,\theta^+\) such that:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Their complete diameter-\(M\) fresh damage-word laws, and hence every
  experiment in the calibration contract, agree exactly.
\item
  Their total intensities, first length moments and second length
  moments agree; both have \(\chi=b\). For a common \(a>0\), both equal
  \(a\ell^{-p}\) for all sufficiently large \(\ell\).
\item
  Their selected stationary probabilities satisfy
  \(h_{\theta^-}(k)\le\eta\) and \(h_{\theta^+}(k)\ge c_b\).
\end{enumerate}

The target and pair may depend on \(M,K,\eta\). They are fixed before
any experimental repetitions. In particular, the worst expected absolute
prediction error over this pair is at least \((c_b-\eta)/2\), even when
the common moments and eventual tail parameters are supplied exactly.

For the following results put

\[
u_0=\frac{1+\sqrt{1-8b}}2,\qquad a_0=\frac b{u_0},\qquad q=4a_0<1. \tag{2.8}
\]

\textbf{Theorem 2.2 (uniform-tail characterization).} For any nonempty
class \(\mathcal F\) of laws satisfying (2.1) with the same \(m_0,b\),
put

\[
e_{\mathcal F}(N)=\sup_{\theta\in\mathcal F}A_\theta(N),\quad
F_{\mathcal F}(T)=\sup_{\theta\in\mathcal F,\ C\text{ finite}}\Delta_\theta^C(T),\quad
F_{\mathcal F}^{\rm site}(T)=\sup_{\theta\in\mathcal F}\Delta_\theta^{\{0\}}(T).
\]

Then the following conditions are equivalent:

\[
\begin{split}
e_{\mathcal F}(N)\longrightarrow0
&\quad\Longleftrightarrow\quad
 \sup_{\theta\in\mathcal F}\sum_{\ell\ge N}w_\ell\theta_\ell\longrightarrow0\\
&\quad\Longleftrightarrow\quad F_{\mathcal F}^{\rm site}(T)\longrightarrow0
 \quad\Longleftrightarrow\quad F_{\mathcal F}(T)\longrightarrow0.
\end{split}                                                   \tag{2.9}
\]

Section 4.2 proves the equivalence. An evaluable common envelope turns
this qualitative criterion into a numerical history cap.

\textbf{Theorem 2.3 (prediction intervals under a common envelope).}
Under (2.1) and (2.6), there is an explicit function \(V_E(N)\le a_0\),
tending to zero on positive integers, for which
\(p_\theta(C)\le V_E(|C|)\) for every nonempty finite \(C\).

For a nonempty finite target \(C\), if a supplied law \(Q\) on complete
damage words of \(W=[\min C-T,\max C]\) satisfies
\(\|P_{\theta,W}-Q\|_{\rm TV}\le\delta\) for every compatible
\(\theta\), define, using \(T\) independent \(Q\) words,

\[
z_Q=\Pr_Q(U_T=\varnothing),\qquad
r_Q=\mathbb E_Q[\mathbf1_{\{U_T\ne\varnothing\}}V_E(|U_T|)],
\qquad e_T=\min(1,T\delta).
\]

Then every compatible law satisfies

\[
p_\theta(C)\in
[\max(0,z_Q-e_T),\ \min(1,z_Q+r_Q+e_T)].                    \tag{2.10}
\]

Total variation throughout is the supremum of event-probability
differences. Under (2.7), one may use

\[
V(N)=\min(a_0,C_pN^{-\epsilon}),\qquad
C_p=c_p(b)B,\quad c_p(b)=\frac{q(1+q)}{b(1-q)^3}.            \tag{2.11}
\]

\textbf{Theorem 2.4 (sharp class-uniform physical-history scale).} For
fixed \(b\in(0,1/32]\), there are explicit finite constants
\(0<c_-(b)\le C_+(b)<\infty\) such that, for all \(m_0\ge2\),
\(B\ge b\), \(0<\epsilon\le1\) and integers \(T\ge1\),

\[
\begin{split}
c_-(b)S(T)&\le
 \sup_{\theta\in\mathcal K}\Delta_\theta^{\{0\}}(T)
 \le\sup_{\theta\in\mathcal K,\ C\text{ finite}}\Delta_\theta^C(T)
 \le C_+(b)S(T),\\
S(T)&=\min\{b, B[\max(m_0,T)]^{-\epsilon}\}.
\end{split}                                                \tag{2.12}
\]

One may take \(c_-(b)=(1-a_0)/(128(1+b))\). For fixed class parameters
this is \(\Theta(T^{-\epsilon})\). For

\[
0<\tau<c_-(b)\min\{b,Bm_0^{-\epsilon}\},                    \tag{2.13}
\]

any deterministic all-open history cap with uniform error at most
\(\tau\) satisfies \(T\ge(c_-(b)B/\tau)^{1/\epsilon}\). A sufficient cap
is

\[
T=\max\{1,\lceil(C_t(b)B/\tau)^{1/\epsilon}\rceil\},          \tag{2.14}
\]

where \(C_t(b)\) is given in Section 6. The lower-bound law may vary
with \(T\): the matching scale in (2.12) describes the worst error over
the class. Define the deterministic all-open truncation depth

\[
\mathcal T_{\mathcal K}(\tau)=\inf\{T\ge1:T\in\mathbb N,\ F_{\mathcal K}(T)\le\tau\}.
\]

Equations (2.13)--(2.14) give matching orders for this deterministic
all-open physical-history depth. Section 8 records separate sufficient
sample and site costs for a specified observation protocol.

\subsection{3. Exact local calibration and its stationary
obstruction}\label{exact-local-calibration-and-its-stationary-obstruction}

\subsubsection{3.1. What a complete local word
determines}\label{what-a-complete-local-word-determines}

For a finite observed set \(A\), the origins of length-\(\ell\)
intervals hitting it form \(\bigcup_{x\in A}[x-\ell+1,x]\). Thus

\[
\Pr(A\cap D=\varnothing)=
\exp\left[-\sum_\ell\theta_\ell U_\ell(A)\right],\qquad
U_\ell(A)=\left|\bigcup_{x\in A}[x-\ell+1,x]\right|.           \tag{3.1}
\]

If \(A\ne\varnothing\), \(\operatorname{diam}(A)\le M\) and \(\ell>M\),
those origin intervals overlap and

\[
U_\ell(A)=\ell+\operatorname{diam}(A).                     \tag{3.2}
\]

Consequently a complete diameter-\(M\) word depends on the long
intensities only through \(\sum_{\ell>M}\theta_\ell\) and
\(\sum_{\ell>M}\ell\theta_\ell\), once the intensities at lengths at
most \(M\) are specified. Void probabilities for all subsets determine
every binary pattern by inclusion--exclusion. This is the lattice
counterpart of the Boolean capacity calculation in {[}LP18, Theorem
17.3{]}. Matching the second length moment adds information without
changing this local equality.

There is no conflict with identification from all lags. Set
\(\lambda=\sum_\ell\ell\theta_\ell\),
\(\Gamma_d=\sum_{\ell>d}(\ell-d)\theta_\ell\), and
\(Y_x=\mathbf1_{\{x\in D\}}\). Directly from (3.1),

\[
\operatorname{Cov}(Y_0,Y_d)=e^{-2\lambda}(e^{\Gamma_d}-1),
\qquad \theta_\ell=\Gamma_{\ell-1}-2\Gamma_\ell+\Gamma_{\ell+1}. \tag{3.3}
\]

Thus exact covariances at every lag identify the intensity sequence
inside this model class. The covariance identity is the lattice
counterpart of {[}LP18, Theorem 17.8{]}. Theorem 17.10 there identifies
a continuum Boolean model's intensity and centred grain law from its
full capacity functional; here the second-difference formula proves
identification within the declared lattice-interval class. The
obstruction concerns a bounded window.

\textbf{Proposition 3.1 (equality of adaptive local transcripts).}
Suppose two laws have the same complete damage-word distribution on
every window of diameter at most \(M\). Every \(M\)-local observation
policy defined in Section 2.2 has the same transcript law under the two
models. The conclusion includes all measurable forecasts based on the
transcript and the policy's independent random seed.

\textbf{Proof.} Include the random seed in the transcript and couple it
identically. Conditional on any matched prefix, the next decision rule
chooses the same window and continuation or stopping decision in both
models. If it requests a fresh row, the conditional word law is the same
supplied marginal, since the row is independent of the prefix. Couple
that word identically. Every recovery readout and every arm using it is
then the same measurable function of the matched history. This
inductively couples every finite prefix identically, including a stopped
transcript extended by a fixed terminal symbol. Equality of all
finite-prefix laws gives equality of countable transcript laws, hence of
any measurable output. Reusing a row within its already supplied window
is postprocessing and introduces no new kernel. Repeating experiments on
fresh rows repeats this argument. \(\square\)

\subsubsection{3.2. A three-moment
construction}\label{a-three-moment-construction}

Let \(D=M+1\), \(K_D=(5D^2+2D)/2\), \(s=b/(2K_D)\), and

\[
S_p=\sum_{\ell\ge m_0}w_\ell\ell^{-p},\qquad a=b/(2S_p).
\]

Take \(q^-=(\delta_D+\delta_{3D})/2\). For an integer
\(L\ge\max(2k,3D)\), put \(d=L-2D\) and

\[
q^+=\frac D{d+D}\delta_D+\left(1-\frac Dd\right)\delta_{2D}
                    +\frac{D^2}{d(d+D)}\delta_L.            \tag{3.4}
\]

Both are probability distributions with first moment \(2D\) and second
moment \(5D^2\). For \(q^+\), the centred first moment about \(2D\) is
zero and the centred second moment is \(D^2\): the two noncentral
weights satisfy \(w_D=(d/D)w_L\). Set

\[
\theta_\ell^\pm=a\ell^{-p}+s q^\pm(\ell).                 \tag{3.5}
\]

All added atoms lie above \(M\). The zeroth, first and second moments
match, and \(\chi=aS_p+sK_D=b\). Equations (3.1)--(3.2) give exact
complete-word equality. After their finitely many additional lengths,
both laws are exactly \(a\ell^{-p}\).

An interval \([z,z+L-1]\) born \(j\) rows earlier leaves, under erosion
alone, the remnant \([z+j,z+L-1]\). Since (2.2) is monotone, this
remnant remains contained in the actual holes, irrespective of other
damage. For a target \([0,k-1]\), counting origins and ages gives

\[
h_\theta(k)\ge1-\exp\left[-\theta_L
                         \frac{(L-k+1)(L-k+2)}2\right].     \tag{3.6}
\]

For the added length-\(L\) atom of \(\theta^+\), \(L\ge2k\) and
\(d(d+D)\le L^2\) make the exponent at least \(sD^2/8\ge b/48\). Hence
\(h_{\theta^+}(k)\ge c_b\).

The low law \(\theta^-\) is fixed before choosing \(k\). Section 4
proves that its stationary block probabilities tend to zero whenever
\(\chi<\infty\) and the small-budget bound holds. Choose \(k\ge K\) with
\(h_{\theta^-}(k)\le\eta\), then choose \(L\). This proves Theorem 2.1
without a stationary amplitude theorem or a regular-variation limit.

If a randomized forecast \(Z\) has the same output law under two targets
\(h_-<h_+\), the triangle inequality gives

\[
\max_\sigma\mathbb E_\sigma|Z-h_\sigma|\ge\frac{h_+-h_-}2,
\qquad
\max_\sigma\mathbb E_\sigma(Z-h_\sigma)^2\ge\frac{(h_+-h_-)^2}4. \tag{3.7}
\]

For positive \(h_-\), minimizing the maximum relative square error gives
\([(h_+-h_-)/(h_++h_-)]^2\). These are elementary identical-output
bounds. The common eventual exponent and coefficient supply no common
onset scale for stationary extrapolation, paralleling the distinction
between pointwise tail assumptions and quantified uniform classes in
{[}CK15{]}.

\subsection{4. Spatial certificates for compatible
laws}\label{spatial-certificates-for-compatible-laws}

The proof begins with conditional correlation (Appendix A.1), then
constructs the positive phase before passing to stationary flux and the
spatial tree bound (A.2--A.4). Target compression (B.1) transfers block
bounds to arbitrary finite sets. The checkpoint comparison (B.2) and
flux then control boundary marginals in Section 5, which feed the
physical-time restart in Section 6. None of these spatial or checkpoint
arguments uses a history-rate conclusion. We first record their spatial
consequences.

\textbf{Lemma 4.1 (phase, compression and tree bound).} Under (2.1),
\(u_\theta\ge u_0\). For every nonempty finite \(C\),

\[
p_\theta(C)\le h_\theta(|C|)\le\Pr(X_\theta\ge|C|).          \tag{4.1}
\]

For a nonzero law, \(X_\theta\) is the total cost of a binary tree with
independent identically distributed node variables. A node is active
with probability \(a_\theta=\chi_\theta/u_\theta\) and then has a
positive integer cost \(W_\theta\) with

\[
\Pr(W_\theta\ge N)=A_\theta(N)/\chi_\theta.
\]

An active node has two children; an inactive node has cost zero and no
children. For the zero law set \(X_0=0\); no conditional positive cost
is required. This is a spatial comparison tree, whose cost is a spatial
length.

For a nonzero law satisfying (2.6), combine activity and cost in one
node variable \(Y_\theta\), zero at an inactive node. Its tails obey

\[
\Pr(Y_\theta\ge N)=A_\theta(N)/u_\theta\le E_N/u_0.           \tag{4.2}
\]

The right side is a valid integer-variable tail, with mass \(1-a_0\) at
zero. Independent quantile couplings at all potential vertices embed the
actual comparison tree in this common tree. This couples activation and
cost together; a bound on the conditional positive cost alone would
divide by the unknown \(\chi_\theta\).

The common tree has \(J\) active nodes with

\[
\Pr(J=j)=\operatorname{Cat}(j)a_0^j(1-a_0)^{j+1}\le q^j.
\]

Given its shape, the positive costs are independent with tails
\(E_N/b\). For integers \(m\ge2,N\ge1\), define

\[
\begin{aligned}
U_{E,m}(N)&=\min\left\{a_0,
 \sum_{j=1}^{m-1}\operatorname{Cat}(j)a_0^j(1-a_0)^{j+1}
       \min\left(1,\frac{jE_{\lceil N/j\rceil}}b\right)
       +\frac{q^m}{1-q}\right\},\\
V_E(N)&=U_{E,N+1}(N).
\end{aligned}                                             \tag{4.3}
\]

A sum of \(j\) positive costs at least \(N\) has one cost at least
\(\lceil N/j\rceil\). The union bound and the Catalan bound prove (4.3).
Every fixed-\(j\) term tends to zero and the summands are dominated by
\(q^j\), so \(V_E(N)\to0\). The zero law satisfies the same certificate
directly.

Under (2.7), \(A_\theta(N)\le\min(b,BN^{-\epsilon})\). Conditional on
\(J=j\), the cost-sum tail is at most
\((B/b)j^{1+\epsilon}N^{-\epsilon}\le(B/b)j^2N^{-\epsilon}\). Summing
\(j^2q^j\) proves (2.11). For each individual law with \(\chi<\infty\),
use its own \(A_\theta(N)\to0\) in the same argument to obtain
\(h_\theta(N)\to0\).

Stationary harmonicity and the finite-history ancestor identity give

\[
p_\theta(C)=\mathbb E_\theta p_\theta(U_T)
=p_{\theta,T}(C)+
  \mathbb E_\theta[\mathbf1_{\{U_T\ne\varnothing\}}p_\theta(U_T)]. \tag{4.4}
\]

For \(T\) independent complete-word maximal couplings, the chance of any
mismatch is at most \(e_T\). Under \(Q\), the bounded function
\(p_\theta(U_T)\) lies between \(\mathbf1_{\{U_T=\varnothing\}}\) and
that indicator plus \(\mathbf1_{\{U_T\ne\varnothing\}}V_E(|U_T|)\). This
proves (2.10).

Define \(\tau_\varnothing=\inf\{s\ge0:U_s=\varnothing\}\). By
finite-history reversal,
\(p_{\theta,T}(C)=\Pr_C(\tau_\varnothing\le T)\). The same monotone
prehistory construction defining \(p_\theta(C)\) therefore gives
directly

\[
p_\theta(C)=\Pr_C(\tau_\varnothing<\infty),\qquad
\Delta_\theta^C(T)=\Pr_C(T<\tau_\varnothing<\infty).
\]

The Markov property and compression now yield

\[
\Delta_\theta^C(s+t)=\mathbb E_C\Delta_\theta^{U_s}(t),\qquad
0\le\Delta_\theta^C(t)\le h_\theta(|C|)\quad(C\ne\varnothing). \tag{4.5}
\]

These identities hold for each law and each seed before a class supremum
is taken. They include the empty target and the zero law with zero
defect.

\subsubsection{4.1. A common finite horizon for a general
envelope}\label{a-common-finite-horizon-for-a-general-envelope}

The envelope alone gives a uniform deterministic history horizon,
although the following sufficient cap can be very large. First,
\(V_E(N)\) in (4.3) is nonincreasing for \(N\ge1\). For fixed \(m\),
every summand decreases with \(N\). Increasing \(m\) to \(m+1\) adds at
most \(q^m\) and decreases the geometric remainder by exactly \(q^m\).
Thus both changes decrease the bound, including after clipping at
\(a_0\).

Fix a desired error \(\tau>0\). Choose an integer \(K_0\ge1\) with
\(V_E(K_0+1)\le\tau/3\), put \(\gamma=\tau/[3a_0(K_0+1)^2]\), and choose

\[
N_0\ge\lceil(m_0+1)/2\rceil,\quad E_{N_0}\le\gamma/8,
\quad R_0=2N_0-1,\quad
\beta_0=\frac{\gamma}{2\sum_{\ell=m_0}^{R_0}\ell},\quad
\eta_*=\left(\frac{\beta_0}{1+\beta_0}\right)^{K_0}>0.        \tag{4.6}
\]

These choices exist because the envelope tends to zero. For every finite
input set, the expected average occupation of sizes \(1,\ldots,K_0\)
over \(s=0,\ldots,R-1\) is bounded by

\[
\max\left\{\frac{K_0+1}{R}+\gamma(K_0+1)^2,
                  \frac1{R\eta_*}\right\}.                \tag{4.7}
\]

Here is a direct proof uniform in the law. Let \(R_D(C)=|C\cap D|\)
count hit sites in a fresh row. For \(j=|C|\),
\(\mathbb ER_D(C)\le j\lambda_\theta\), regardless of dependence among
the hit indicators. If \(\lambda_\theta\le\gamma\), use the bounded
potential \(F(C)=\min(|C|,K_0+1)\). For \(1\le j\le K_0\), no hit has
probability at least \(1-j\lambda_\theta\) and raises the potential by
at least one; on a hit its loss is at most \(j\). Thus its expected
drift is at least
\(1-j(j+1)\lambda_\theta\ge1-\lambda_\theta(K_0+1)^2\).

For \(j\ge K_0+1\), a potential decrease requires at least \(j-K_0\) hit
sites, and its magnitude is at most \(K_0+1\). Markov's inequality
therefore gives

\[
\begin{split}
\mathbb E\big[(F(C)-F(G_D(C)))_+\big]
&\le(K_0+1)\Pr(R_D(C)\ge j-K_0)\\
&\le(K_0+1)\frac{j\lambda_\theta}{j-K_0}
\le\lambda_\theta(K_0+1)^2.
\end{split}
\]

The empty state has zero drift. Combining the cases yields drift at
least \(\mathbf1_{\{1\le|C|\le K_0\}}-\lambda_\theta(K_0+1)^2\).
Telescoping and \(0\le F\le K_0+1\) give

\[
\frac1R\sum_{s=0}^{R-1}\Pr_C(1\le|U_s|\le K_0)
\le\frac{K_0+1}{R}+\lambda_\theta(K_0+1)^2,
\]

which proves the first term in (4.7).

If \(\lambda_\theta\ge\gamma\), the inequality

\[
\sum_{\ell\ge2N_0}w_\ell\theta_\ell\le4A_\theta(N_0)
\le4E_{N_0}\le\gamma/2                                    \tag{4.8}
\]

follows from \((\ell-N_0+1)(\ell-N_0+2)\ge\ell(\ell+1)/4\). Since
\(w_\ell\ge\ell\), some supported length at most \(R_0\) has intensity
at least \(\beta_0\). At every visit to a nonempty set of at most
\(K_0\) sites, require that length at each site-origin. These
independent atoms kill the set in one row with probability at least
\((1-e^{-\beta_0})^{K_0}\ge\eta_*\). Absorption events at distinct times
are disjoint, so their total probabilities sum to at most one. This
proves the second term in (4.7).

The absorption formula makes the true remainder nonincreasing in time.
For each law and seed, (4.4) gives

\[
\Delta_\theta^C(R)\le V_E(K_0+1)+\frac{a_0}{R}
 \sum_{s=0}^{R-1}\Pr_C(1\le|U_s|\le K_0).
\]

Using (4.7) therefore gives \(\sup_{\theta,C}\Delta_\theta^C(R)\le\tau\)
whenever

\[
R\ge\max\{1,3a_0(K_0+1)/\tau,3a_0/(\tau\eta_*)\}.         \tag{4.9}
\]

The zero law belongs to the low-intensity branch. This proof establishes
a last-cut guarantee over all finite targets without assuming a monotone
realized ancestor size or a monotone expected cardinality certificate.
Evaluating the cap requires numerical access to the supplied envelope
and conservative arithmetic. Section 6 derives the polynomial rate under
the moment restriction without using this cap.

\subsubsection{4.2. The exact uniform-tail
criterion}\label{the-exact-uniform-tail-criterion}

We prove (2.9). Set
\(Q_{\mathcal F}(N)=\sup_{\theta\in\mathcal F}\sum_{\ell\ge N}w_\ell\theta_\ell\).
The coefficient bound used in (4.8) and the definition of \(A_\theta\)
give

\[
Q_{\mathcal F}(2N)\le4e_{\mathcal F}(N),\qquad
e_{\mathcal F}(N)\le Q_{\mathcal F}(N).                       \tag{4.10}
\]

Hence either uniform tail condition implies the other. If
\(e_{\mathcal F}(N)\to0\), take \(E_1=b\) and \(E_N=e_{\mathcal F}(N)\)
for \(N\ge2\); Section 4.1 gives \(F_{\mathcal F}(T)\to0\). This implies
the corresponding single-site convergence.

Conversely, length-\(\ell\) atoms at ages at least \(T\) whose
individual erosion remnant covers zero have total intensity
\(A_\theta(T+1)\). These old atoms are independent of the latest \(T\)
rows, and their remnants are contained in the actual hole field. Thus

\[
\Delta_\theta^{\{0\}}(T)
\ge(1-p_{\theta,T}(\{0\}))(1-e^{-A_\theta(T+1)})
\ge\frac{1-a_0}{1+b}A_\theta(T+1).                           \tag{4.11}
\]

Here \(p_{\theta,T}(\{0\})\le a_0\), \(A_\theta(T+1)\le b\), and
\(1-e^{-x}\ge x/(1+b)\) for \(0\le x\le b\). Taking the supremum gives

\[
F_{\mathcal F}^{\rm site}(T)\ge\frac{1-a_0}{1+b}e_{\mathcal F}(T+1).
\]

Thus single-site uniform forgetting forces \(e_{\mathcal F}(N)\to0\),
closing all implications. No maximizing law is required. This proof
concerns a tail restriction on the law class itself; it does not assume
that bounded calibration identifies that restriction.

\subsection{5. A boundary comparison valid for the entire moment
class}\label{a-boundary-comparison-valid-for-the-entire-moment-class}

\subsubsection{5.1. Flux and a comparison
distribution}\label{flux-and-a-comparison-distribution}

Write \(h_k=h_\theta(k)\), \(u=u_\theta\), and

\[
d_k=h_k-h_{k+1}
=\Pr([-k+1,0]\subset H_\theta,\ 1\notin H_\theta).            \tag{5.1}
\]

The \(d_k\) are nonnegative and nonincreasing, and
\(\sum_{k\ge1}d_k=h_1\). Define a nonnegative integer variable
\(Z_\theta\) by

\[
\Pr(Z_\theta\ge k)=d_k/u,\quad k\ge1.                     \tag{5.2}
\]

These are valid tails: \(d_1/u\le a_0/u_0<1\) and \(d_k\to0\). In
particular,

\[
\mathbb EZ_\theta=h_1/u\le\mu_b:=b/u_0^2<1/8.               \tag{5.3}
\]

For \(k\ge2\), monotonicity gives
\(\lfloor k/2\rfloor d_k\le h_{\lceil k/2\rceil}\). Therefore, under
(2.7),

\[
\Pr(Z_\theta\ge k)\le L k^{-1-\epsilon},\qquad
L=3\,2^\epsilon C_p/u_0.                                  \tag{5.4}
\]

The bound also holds at \(k=1\), since \(C_p\ge4B/u_0\) and
\(L\ge12\mu_b\). Thus \(\Pr(Z_\theta>y)\le L y^{-1-\epsilon}\) for all
real \(y>0\).

\subsubsection{5.2. Conditional boundary kernels and single-time
domination}\label{conditional-boundary-kernels-and-single-time-domination}

Insert the right hole ray \([0,\infty)\) into the stationary baseline.
Let \(\Lambda_t\) be the left endpoint of its right-infinite hole
component after \(t\) fresh rows. The ray-constrained open paths are
exactly those whose coordinate at row zero is at most \(-1\). Thus the
deterministic checkpoint in Lemma B.1 is row zero with cap \(c=-1\). At
row \(t\) every site in \([t,\infty)\) is deterministically unreachable.
Put \(X_t=t-\Lambda_t\) and \(J_t=\Lambda_t+1-\Lambda_{t+1}\ge0\).

\textbf{Corollary 5.1 (ray specialization of the checkpoint
comparison).} At every fixed time \(t\ge0\) and every boundary value
\(x\) of positive probability,

\[
\Pr(J_t\ge k\mid\Lambda_t=x)\le d_k/u,\qquad k\ge1.          \tag{5.5}
\]

\textbf{Proof.} To display the prehistory explicitly, start fully open
at row \(-n\). Write \(H_t^{0,n}\) for the unrestricted holes and
\(H_t^{c,n}\) for the holes after requiring coordinate at most \(-1\) at
row zero. This latter restriction inserts the ray into the
finite-prehistory baseline at that row. For \(z=x-1\) define

\[
A_z^n=\{z\notin H_t^{0,n}\},\quad O_z^n=\{z\notin H_t^{c,n}\},\quad
R_x^n=\{[x,t-1]\subset H_t^{c,n}\}.
\]

For \(x\le t\), the event \(\{\Lambda_t^n=x\}\) is precisely
\(O_z^n\cap R_x^n\); \(R_t^n\) is certain. Both events read finitely
many terminal coordinates. On \(O_z^n\), Lemma B.1(i) identifies the old
fields strictly left of \(z\). On \(O_z^n\cap R_x^n\), the eroded
constrained ray starts at \(x+1\), while \(z\) and \(x\) are open in the
eroded field.

For any hole field \(H\), let

\[
f_{k,x}(H)=\Pr_D\big([x-k+1,x]\subset(E(H)\setminus\{z,x\})\cup D\big),
\]

where \(D\) is an independent fresh row. Clamping \(z,x\) open makes
\(f_{k,x}\) a bounded increasing function only of old hole coordinates
strictly left of \(z\): the other queried eroded sites are at most
\(z-1\), and erosion there reads that site and its left neighbour. On
the boundary event, this clamp changes nothing in the constrained eroded
exterior. Consequently

\[
\Pr(J_t^n\ge k\mid\Lambda_t^n=x)
=\mathbb E[f_{k,x}(H_t^{0,n})\mid O_z^n,R_x^n].
\]

Part (ii) of Lemma B.1 first removes the right increasing hole event
\(R_x^n\). Part (iii) then replaces constrained openness by unrestricted
openness. They give, in this order,

\[
\mathbb E[f_{k,x}(H_t^{0,n})\mid O_z^n,R_x^n]
\le\mathbb E[f_{k,x}(H_t^{0,n})\mid O_z^n]
\le\mathbb E[f_{k,x}(H_t^{0,n})\mid A_z^n].                  \tag{5.6}
\]

Now let \(n\to\infty\) under the common increasing-prehistory
construction. For fixed \(t,x,k\), all fields and observables just used
depend on finitely many terminal sites. Their indicators and
expectations converge. If \(\Pr(\Lambda_t=x)>0\), the probabilities of
\(O_z^n\cap R_x^n\) converge to a positive number and are eventually
positive, as are those of \(O_z^n\); \(\Pr(A_z^n)\to u>0\). Passing the
conditional ratios to the limit is therefore valid. The unrestricted
terminal field has the stationary law of \(H_\theta\). Finiteness of the
ray boundary follows as in Appendix B.2: sufficiently far to the
permitted side it agrees with a positive-density stationary open field,
while the other side contains a deterministic unreachable ray.

Put \(B=E(H_\theta)\) and \(\Gamma=\{z,x\notin B\}\). The event
\(A_z=\{z\notin H_\theta\}\) is contained in \(\Gamma\). On \(\Gamma\)
clamping is immaterial, so the last conditional expectation in the
stationary limit of (5.6) is at most

\[
\frac{\Pr(\Gamma,\ [x-k+1,x]\subset B\cup D)}u
\le\frac{h_k-h_{k+1}}u.                                   \tag{5.7}
\]

Indeed \(B\subset B\cup D\), whose law is \(H_\theta\), and \(B(x)=0\)
on \(\Gamma\) excludes the event that the block was already contained in
\(B\). The probabilities of the new and old block events are \(h_k\) and
\(h_{k+1}\). This proves (5.5). \(\square\)

We transfer the conditional increment bounds to fixed-time positions
through an auxiliary chain with the same one-time marginals. Define

\[
K_t(x,\cdot)=\mathcal L(J_t\mid X_t=x)
\]

at states of positive marginal probability, and set \(K_t(x,\{0\})=1\)
at the other nonnegative integer states. On this countable state space
the kernel and its quantile are measurable. For \(0<v<1\), use the
quantile convention

\[
K_t^{-1}(x,v)=\min\{j\in\mathbb N_0:K_t(x,\{0,\ldots,j\})\ge v\},
\]

and write \(F_{Z_\theta}^{-1}(v)\) for the corresponding quantile of
\(Z_\theta\). Take independent \(\operatorname{Uniform}(0,1)\) variables
\(V_1,V_2,\ldots\), independent also of \(X_0^\circ\), whose law is that
of \(X_0\). Construct

\[
\widehat X_0=X_0^\circ,\qquad
\widehat X_{t+1}=\widehat X_t+K_t^{-1}(\widehat X_t,V_{t+1}),\qquad
Z_{\theta,i}=F_{Z_\theta}^{-1}(V_i).                         \tag{5.7a}
\]

The identity \(X_{t+1}=X_t+J_t\) gives the induction step for equal
one-time marginals. For each \(y\in\mathbb N_0\), using the preceding
marginal equality,

\[
\Pr(\widehat X_{t+1}=y)
=\sum_{x=0}^{y}\Pr(X_t=x)K_t(x,\{y-x\})
=\Pr(X_{t+1}=y).
\]

Thus \(\widehat X_t\stackrel{d}=X_t\) at every fixed time; the argument
uses only the conditional increment law given \(X_t\). By (5.5), every
projected increment in (5.7a) is at most \(Z_{\theta,t+1}\) in this
coupling; the zero-increment kernels satisfy the same bound. The
\(Z_{\theta,i}\) are independent and also independent of \(X_0^\circ\).
Thus for each fixed integer \(T\),

\[
X_T\le_{\rm st}X_0^\circ+\sum_{i=1}^TZ_{\theta,i},\qquad
\Pr(X_0^\circ\ge k)=h_\theta(k),                            \tag{5.8}
\]

where the comparison variables are independent. At time zero
\(X_0\ge k\) is exactly the event that the \(k\) sites immediately left
of the inserted ray are baseline holes. The construction uses the actual
conditional increment kernels and permits history-dependent physical
increments. It reproduces one-time marginals; the fixed-time bound (5.8)
is the input used in Section 6. An initially empty exterior is coupled
below the stationary hole exterior and has no larger retreat. Reflection
and the shear \(x\mapsto t-x\) give the other endpoint for ordinary
propagation with increments \(0,-1\). Under zero damage \(X_0=Z=0\) and
the edges are deterministic.

\subsection{6. Physical-time restart and the matching lower
bound}\label{physical-time-restart-and-the-matching-lower-bound}

The one-source restart and remaining-time induction are also used in the
companion response paper {[}H26b, Supplement S2.2--S2.3{]}. The input
here is the class-uniform control of the boundary distribution in
(5.2)--(5.8). Truncation of its comparison variables gives a fixed
failure probability throughout the recovery-budget regime (2.1), with
the threshold depending explicitly on \(B,\epsilon\). This yields the
rate over the entire moment class (2.7), with the dependence on the
budget, exponent and minimum length displayed below.

\subsubsection{6.1. A fixed-error boundary
estimate}\label{a-fixed-error-boundary-estimate}

Use the following constants, depending on \(b\) except where displayed:

\[
\begin{gathered}
g=1/8-\mu_b,\quad d_0=g/16,\quad d_1=15g/16,\quad
\eta_0=1/4,\quad \delta_0=(\eta_0-3a_0)/2,\\
r=\min\left(1/2,\frac{2\delta_0d_1^2}{3\mu_b}\right),\quad
J_\epsilon=C_p d_0^{-\epsilon}+Lr^{-1-\epsilon},\quad
n_0=\max\{1,\lceil(3J_\epsilon/\delta_0)^{1/\epsilon}\rceil\}.
\end{gathered}                                             \tag{6.1}
\]

All are positive. For example \(u_0\ge3/4\), \(a_0\le1/24\) and
\(\mu_b\le1/18\), so \(g>0\) and \(\delta_0\ge1/16\). The threshold
\(n_0\) can grow rapidly as \(\epsilon\) decreases; the final multiplier
is controlled through \(n_0^\epsilon\), as shown in Section 6.3.

Truncate the independent comparison variables at \(rT\):
\(Y_i=Z_i\mathbf1_{\{Z_i\le rT\}}\). The event of an omitted large
summand costs at most \(Lr^{-1-\epsilon}T^{-\epsilon}\). Since
\(Y_i^2\le rTY_i\) and \(\mathbb EY_i\le\mu_b\), Chebyshev yields

\[
\Pr\left(\sum_{i=1}^TZ_i>(\mu_b+d_1)T\right)
\le Lr^{-1-\epsilon}T^{-\epsilon}+\frac{\mu_br}{d_1^2}
\le Lr^{-1-\epsilon}T^{-\epsilon}+2\delta_0/3.                \tag{6.2}
\]

Splitting \(X_0^\circ\) at \(d_0T\) and using (5.8) bounds either
half-line's retreat beyond \(T/8\) by

\[
\Phi(T)=J_\epsilon T^{-\epsilon}+2\delta_0/3.              \tag{6.3}
\]

Only a fixed small failure probability is needed. At \(T=8n-1\) and
\(n\ge n_0\), \(\Phi(T)\le\delta_0\). No endpoint logarithm or moment
above order \(2+\epsilon\) enters this step.

\subsubsection{6.2. One selected point and one output
interval}\label{one-selected-point-and-one-output-interval}

For ordinary propagation \(F_D(C)=(C\cup(C-1))\setminus D\), the
following deterministic path statement supplies the geometric input to
the restart.

\textbf{Lemma 6.1 (prefix exchange for a surviving source).} Fix an
integer \(T\ge0\) and any common disaster rows \(D_1,\ldots,D_T\). Let
\(A_T^S\) be the sites reachable from a source set \(S\) at row zero by
open paths with increments \(0,-1\). If \(A_T^{\{y\}}\ne\varnothing\),
write \(L=\min A_T^{\{y\}}\) and \(R=\max A_T^{\{y\}}\). Then

\[
L=\min A_T^{[y,\infty)},\qquad
R=\max A_T^{(-\infty,y]},\qquad
A_T^{\{y\}}=A_T^{\mathbb Z}\cap[L,R].                       \tag{6.3a}
\]

\textbf{Proof.} Two allowed paths whose endpoint order reverses their
starting order meet at an integer vertex: the difference of their
coordinates changes by at most one at each step. At a meeting vertex,
the prefix of either open path can be concatenated with the suffix of
the other.

If a path from \([y,\infty)\) ended strictly left of \(L\), it would
meet a path from \(y\) to \(L\). Swapping prefixes would give a path
from \(y\) to that smaller endpoint, a contradiction. Inclusion of the
point source in the half-line gives the reverse inequality and proves
the first equality. A path from \((-\infty,y]\) ending strictly right of
\(R\) meets a path from \(y\) to \(R\) and gives the symmetric
contradiction, proving the second equality.

Now take \(w\in A_T^{\mathbb Z}\cap[L,R]\) and an open path to \(w\)
starting at \(q\). If \(q\le y\), compare it with a path from \(y\) to
\(L\): their starting and ending orders force a meeting. If \(q\ge y\),
compare it with a path from \(y\) to \(R\). In either case the prefix
from \(y\) and the suffix to \(w\) form an open path, so
\(w\in A_T^{\{y\}}\). The reverse inclusion is immediate. All statements
are pathwise and require only nonemptiness at the declared finite time.
\(\square\)

For an interval \(J\) of \(n\) sites, the full-open finite-history
baseline has expected hole count at most \(na_0\). Markov's inequality
gives

\[
\Pr(|O^{\rm full}\cap J|<\lceil n/2\rceil)\le2a_0.           \tag{6.4}
\]

There is no conditioning on survival in (6.4).

For actual ancestors, the exact order over \(8n\) rows is

\[
G_{D_{8n}}\cdots G_{D_1}(\{y\})
 =B_- F_{D_{8n}}\cdots F_{D_2}(\{y\}\setminus D_1),
\qquad B_-A=A\cup(A-1).                                  \tag{6.5}
\]

If the first kill leaves \(y\) alive, the \(8n-1\) ordinary rows are
fresh and independent of that kill. Choose \(a\) with \(y\in[a,a+n-1]\)
and let \(J=[a-3n,a-2n-1]\). On both half-line events with retreat at
most \((8n-1)/8\), the ordinary left endpoint is at most

\[
y-7(8n-1)/8<a-5n,
\]

and the right endpoint is at least \(y-(8n-1)/8>a-n\). They enclose
\(J\). The final expansion only adds sites. Therefore

\[
\Pr_y(0<|U_{8n}|<\lceil n/2\rceil)
\le2\Phi(8n-1)+2a_0.                                     \tag{6.6}
\]

For an arbitrary nonempty finite \(C\), choose one point \(y(C)\) before
revealing the next rows. The update preserves unions. If \(C\) has a
small nonempty descendant, the chosen point either died or also has a
small nonempty descendant. Its extinction probability by that time is at
most its eventual extinction probability \(h_\theta(1)\le a_0\). Hence,
uniformly in \(C\) and its geometry,

\[
\Pr_C(0<|U_{8n}|<\lceil n/2\rceil)
\le3a_0+2\Phi(8n-1)\le\eta_0,\qquad n\ge n_0.              \tag{6.7}
\]

The selected family may die while another family survives; the extra
\(a_0\) pays exactly that event. Conditional on any predictable seed,
the future rows still have their original independent law.

\subsubsection{6.3. Remaining-time
induction}\label{remaining-time-induction}

Let
\(F(T)=\sup_{\theta\in\mathcal K,C\text{ finite}}\Delta_\theta^C(T)\).
Apply (4.5), split at \(|U_{8n}|=\lceil n/2\rceil\), use compression on
the large branch and (6.7) on the small nonempty branch. For
\(t\ge1,n\ge n_0\),

\[
F(t+8n)\le C_p\lceil n/2\rceil^{-\epsilon}+\eta_0F(t).     \tag{6.8}
\]

Put

\[
L_0=16(n_0+1),\qquad
K=\max\{2C_p64^\epsilon,\ a_0L_0^\epsilon\}.                 \tag{6.9}
\]

For an integer \(Q\ge L_0\), take \(n=\lfloor Q/16\rfloor\) and
\(t=Q-8n\). Then \(n\ge n_0\), \(\lceil n/2\rceil\ge Q/64\), and
\(Q/2\le t<Q\). The base \(F(j)\le a_0\) for \(1\le j<L_0\) and strong
induction give

\[
F(Q)\le(C_p64^\epsilon+K/2)Q^{-\epsilon}\le KQ^{-\epsilon},  \tag{6.10}
\]

because \(\eta_0 2^\epsilon\le1/2\). The proof uses actual physical row
counts throughout. It uses neither a prior time-rate theorem nor a
spatial tree cost as a time variable.

The constant is linear in the moment budget, uniformly for
\(0<\epsilon\le1\). Indeed set

\[
E_b=c_p(b)[d_0^{-1}+6/(u_0r^2)],\qquad
C_t(b)=\max\{128c_p(b),48a_0E_b/\delta_0+32a_0/b\}.          \tag{6.11}
\]

Then \(J_\epsilon\le E_bB\). If
\(x=(3J_\epsilon/\delta_0)^{1/\epsilon}\), \(n_0\le x+1\) and concavity
gives \(L_0^\epsilon\le16(3J_\epsilon/\delta_0+2)\). Since \(B\ge b\),
(6.9) implies \(K\le C_t(b)B\). Also

\[
F(T)\le\sup_\theta h_\theta(1)
\le\min(a_0,Bm_0^{-\epsilon}/u_0),                          \tag{6.12}
\]

by \(w_\ell\le\ell^2\). Combining (6.10)--(6.12) proves the upper side
of (2.12), with \(C_+(b)=\max(C_t(b),1/u_0)\).

\subsubsection{6.4. Old remnants give the lower
bound}\label{old-remnants-give-the-lower-bound}

For a target interval of length \(k\), atoms at ages at least \(T\)
whose individual eroded remnants cover it have total mean
\(A_\theta(k+T)\). They are independent of the most recent \(T\) rows.
If the finite-history target is not already all holes and an old remnant
covers it, stationary and finite-history indicators differ. Therefore

\[
\Delta_\theta^{[0,k-1]}(T)
\ge(1-p_{\theta,T}([0,k-1]))(1-e^{-A_\theta(k+T)}).           \tag{6.13}
\]

The age convention is that a row-\(0\) mark has age zero; the omitted
past begins at age \(T\).

Choose a fixed positive background \(\theta^0_\ell=c\ell^{-6}\) with
\(\sum\theta^0_\ell\ell^4=H_0=\min(b/8,B/8)\). For each \(T\), let

\[
\ell_T=\max(m_0,2(T+1)),\quad
\beta_T=\min(B/2,(b/4)\ell_T^\epsilon),\quad
\theta^{(T)}=\theta^0+\beta_T\ell_T^{-2-\epsilon}\delta_{\ell_T}. \tag{6.14}
\]

The added moment is at most \(B/2\) and its recovery budget at most
\(b/4\), so the law belongs to \(\mathcal K\). Its eventual exponent
remains six. Moreover

\[
A_{\theta^{(T)}}(T+1)\ge\frac{\beta_T}{8\ell_T^\epsilon}
\ge\frac1{32}\min(b,B\ell_T^{-\epsilon}).                   \tag{6.15}
\]

Use \(1-e^{-A}\ge A/(1+b)\) for \(A\le b\),
\(p_{\theta,T}(\{0\})\le a_0\), and \(\ell_T\le4\max(m_0,T)\). Since
\(4^\epsilon\le4\), (6.13) proves the lower side of (2.12). The cap
consequence follows by first excluding the saturation and \(T\le m_0\)
branches using (2.13). This completes Theorem 2.4.

For an explicit sufficient constant, take \(b=B=31/2048\) and
\(\epsilon=1\). Then \(u_0=31/32\), \(a_0=1/64\), \(C_p=272/3375\),
\(\mu_b=1/62\), \(n_0=8060\), \(L_0=128976\) and \(K=8061/4\). The bound
\(F(T)\le KT^{-1}\) certifies one-percent absolute hole error with
\(T=201525\). This sufficient analytic cap counts physical rows. Section
8 separately accounts for row widths and observations used to learn a
prediction.

\subsection{7. A decaying extrapolation obstruction inside the moment
class}\label{a-decaying-extrapolation-obstruction-inside-the-moment-class}

\textbf{Proposition 7.1.} Fix \(b,B,\epsilon,m_0\) as in (2.7). There
are an explicit \(D_0\) and \(\zeta=\min(B/176,b/76)>0\) such that for
every integer \(D\ge D_0\), two laws in \(\mathcal K\) have identical
diameter-\((D-1)\) calibration contracts, equal primitive moments of
orders zero, one and two, and the same eventual power-law parameters,
but at \(k_D=\lceil7D/2\rceil\) satisfy

\[
h_+(k_D)-h_-(k_D)\ge\frac{\zeta}{16(1+b)}D^{-\epsilon}.      \tag{7.1}
\]

\textbf{Proof.} Use the background \(\theta^0\) in Section 6.4, put
\(s_D=\zeta D^{-2-\epsilon}\) and take

\[
\theta^- =\theta^0+s_D\delta_D+3s_D\delta_{3D},\qquad
\theta^+ =\theta^0+3s_D\delta_{2D}+s_D\delta_{4D}.             \tag{7.2}
\]

Both add-ons have mass \(4s_D\), first moment \(10s_DD\), second moment
\(28s_DD^2\) and recovery budget
\(c_D=s_D(14D^2+5D)\le19\zeta D^{-\epsilon}\). Their higher-moment
coefficients are at most \(88\zeta\le B/2\), and \(c_D\le b/4\). For
\(D\ge m_0\), the laws belong to \(\mathcal K\). Equations (3.1)--(3.2)
prove the calibration equality.

The high law's length-\(4D\) atom gives \(A_+(k_D)\ge s_DD^2/8\), and
hence

\[
h_+(k_D)\ge\zeta D^{-\epsilon}/[8(1+b)].                  \tag{7.3}
\]

For the low law, dominate its tree by one with activity exactly \(a_0\).
Conditional on a positive node, give it a background label with
probability \(\chi_0/b\) and background cost tail \(A_0(N)/\chi_0\); an
add-on label with probability \(c_D/b\) and cost tail
\(A_{\rm add}(N)/c_D\), supported on \([1,3D]\); or a dummy label with
the remaining probability and cost one. For \(N\ge2\) its joint
active-cost tail is \(A_-(N)/u_0\ge A_-(N)/u_-\); at \(N=1\) activity
\(a_0\) dominates \(\chi_-/u_-\). Thus Lemma 4.1's node coupling
applies.

Let \(J\) be its number of positive nodes,
\(\mu=\mathbb EJ=a_0/(1-2a_0)\), and

\[
s_2=\mathbb EJ^2=\frac{a_0(1+4\mu+2\mu^2)}{1-2a_0},\qquad
f_2=s_2-\mu.
\]

Put \(V_i=0\) at an add-on label and equal to its cost otherwise. Tail
summation, or \(W_0\le\ell\) in the length-biased background mixture,
gives
\(\chi_0\mathbb EW_0^2\le\sum_\ell\theta^0_\ell w_\ell\ell^2\le H_0\).
Hence \(\mathbb EV_i^2\le m_2=1+H_0/b\). If total cost is at least
\(k_D\) and at most one add-on node occurs, the non-add-on sum is at
least \(D/2\). Conditional on \(J=j\), its second moment is at most
\(j^2m_2\). Two or more add-on labels cost at most \(f_2(c_D/b)^2/2\).
Therefore

\[
h_-(k_D)\le C_{\rm bg}D^{-2}+C_{\rm pair}\zeta^2D^{-2\epsilon},
\quad C_{\rm bg}=4m_2s_2,\quad C_{\rm pair}=\tfrac12f_2(19/b)^2. \tag{7.4}
\]

Take \(D_0\) to be the ceiling of the maximum of \(m_0,1\) and

\[
[32(1+b)C_{\rm bg}/\zeta]^{1/(2-\epsilon)},\qquad
[32(1+b)C_{\rm pair}\zeta]^{1/\epsilon}.
\]

Each term in (7.4) is then at most \(\zeta D^{-\epsilon}/[32(1+b)]\).
Subtract from (7.3) to prove (7.1). \(\square\)

Equation (3.7) gives a worst expected absolute error of at least half of
(7.1), even with the exact local word law. If an interval has coverage
at least \(1-\alpha\) under each law, \(\alpha<1/2\), its common output
distribution satisfies

\[
\Pr(|I|\ge h_+(k_D)-h_-(k_D))\ge1-2\alpha.                \tag{7.5}
\]

This is a one-sided spatial extrapolation bound at a declared growing
target. The common moment budget makes its gap decay, while Theorem 2.1
retains a constant gap over a broader tail class.

\subsection{8. Prediction procedures and distinct resource
accounts}\label{prediction-procedures-and-distinct-resource-accounts}

\subsubsection{8.1. Complete-word
calibration}\label{complete-word-calibration}

For a nonempty finite target \(C\) under (2.7), choose \(T\) with
\(KT^{-\epsilon}\le\tau\), using (6.9). If \(Q\) approximates the true
complete row word on \([\min C-T,\max C]\) within \(\delta\), uniformly
over compatible laws, then

\[
p_\theta(C)\in[\max(0,z_Q-e_T),\ \min(1,z_Q+\tau+e_T)].     \tag{8.1}
\]

Row coupling transfers the emptiness probability, and the true
stationary remainder lies in \([0,\tau]\). The bound covers every finite
target whose causal window is supplied. Its accuracy input is total
variation of the complete joint word on that window; low-order moments
or separate site marginals do not determine this input.

A corresponding result applies to a shared-history preparation. At row
zero delete disjoint finite root sets \(I_1,I_3\) from the stationary
open field. Let \(X_A\) be the terminal all-hole indicator for a finite
target \(C\) after deleting roots indexed by \(A\subset\{1,3\}\) and
evolving for age \(t\). The four-arm contrast

\[
D=X_{13}-X_1-X_3+X_\varnothing\in\{0,1\}                 \tag{8.2}
\]

uses the same old field and future rows. An empty target has contrast
zero and needs no prediction. For a nonempty target, reverse the \(t\)
future rows first, remove the roots, then reverse the same \(T\) older
rows for every arm. The cut sets satisfy \(C_{13}\subset C_1\cap C_3\)
and \(C_\varnothing=C_1\cup C_3\). With an all-open cut field the
contrast is

\[
d=\mathbf1_{\{C_{13}=\varnothing,C_1\ne\varnothing,C_3\ne\varnothing\}}.
\]

For any recent history, discrepancy from the true contrast has
conditional probability at most

\[
\pi(C_{13})+\pi(C_1)+\pi(C_3),\qquad
\pi(S)=\mathbf1_{\{S\ne\varnothing\}}p_\theta(S).            \tag{8.3}
\]

If \(C_{13}\) is nonempty, a positive true response requires it all
holes. If it is empty, disagreement requires one of the two nonempty
single-arm sources to be all holes. Equality of a single-arm source with
\(C_{13}\) gives exact response zero. These cases prove (8.3).

Condition on future rows and preparation. Older rows are independent of
the resulting seeds, so each of the three expectations in (8.3) is a
true remainder at time \(T\), at most \(\tau\). They need not be
independent of one another. If the complete word on
\([\min C-(t+T),\max C]\) is within \(\delta\) of \(Q\), and
\(d_Q=\mathbb E_Qd\), then

\[
\mathbb E_\theta D\in
[\max(0,d_Q-3\tau-e_{t+T}),\ \min(1,d_Q+3\tau+e_{t+T})].     \tag{8.4}
\]

\subsubsection{8.2. Direct fresh-row
observations}\label{direct-fresh-row-observations}

The inputs to this protocol are the declared class parameters and
observed joint row words; replay uses the known deterministic update. In
contrast, the kernel-based constructions in {[}DLL25, Section 2{]}
specify lower-envelope transition probabilities over admissible pasts.
Fixed-diameter calibration does not supply those kernel inputs.

One can avoid estimating an entire word distribution by observing fresh
words and replaying them. Fix in advance \(J=[a,b_0]\) of \(d\) sites
and a maximum age \(t_{\max}\). Consider all hole targets \(C\subset J\)
and all response queries with \(C\subset J\), disjoint
\(I_1,I_3\subset J\) and \(0\le t\le t_{\max}\). There are at most

\[
m=2^d+(t_{\max}+1)6^d\le(t_{\max}+2)6^d                 \tag{8.5}
\]

indexed queries. The \(6^d\) counts two target memberships and three
root labels per site.

For \(0<\eta,\alpha<1\), put \(\rho=\eta/6\), \(s=\eta/2\),

\[
\begin{gathered}
T=\max(1,\lceil(K/\rho)^{1/\epsilon}\rceil),\quad
H=T+t_{\max},\quad W=[a-H,b_0],\\
N=\left\lceil2\eta^{-2}\left[d\log6+
 \log\frac{2(t_{\max}+2)}\alpha\right]\right\rceil.
\end{gathered}                                            \tag{8.6}
\]

Read \(NH\) independent fresh row words on \(W\) and divide them into
\(N\) disjoint chronological blocks. Each block's first \(T\) rows
supplies old history and its remaining rows supply future history.
Reverse, delete roots and reverse the old rows in the order specified
above. All queries may reuse a block; distinct blocks use disjoint rows.

Hole outputs are Bernoulli emptiness indicators. Response outputs are
also Bernoulli. To see this directly, split the row-zero ancestor set
into \(A_1=S\cap I_1\), \(A_3=S\cap I_3\) and
\(E=S\setminus(I_1\cup I_3)\). For a fixed finite-history hole field put
\(Q_Z=\mathbf1_{\{Z\subset H_T\}}\). The response is

\[
Q_E(1-Q_{A_1})(1-Q_{A_3})\in\{0,1\}.                    \tag{8.7}
\]

The hole bias lies in \([0,\rho]\); response absolute bias is at most
\(3\rho\). For a Bernoulli variable \(Y\), the log moment-generating
function of \(Y-\mathbb EY\) has second derivative at most \(1/4\), so
it is bounded by \(\lambda^2/8\). Chernoff and independent blocks give
\(\Pr(|\bar Y-\mathbb EY|>s)\le2e^{-2Ns^2}\). A union bound over (8.5)
gives one probability-\(1-\alpha\) event on which every hole interval

\[
[\max(0,\bar Y-s),\ \min(1,\bar Y+s+\rho)]                 \tag{8.8}
\]

and every response interval

\[
[\max(0,\bar Y-s-3\rho),\ \min(1,\bar Y+s+3\rho)]          \tag{8.9}
\]

covers its target. The statement holds under whichever admissible law
generates the observations. Queries may be chosen after seeing the data
within the declared domain. Enlarging that domain or stopping early
requires additional confidence control.

The procedure reads \(NH\) row words and \(NH(d+H)\) site values. A
one-step all-open experiment realizes each damage-word observation,
provided \(W\) and its left predecessor are prepared open. Such an
implementation uses up to \(NH\) resets. Replaying one requested query
requires at most order \(4NH(d+H)\) site operations. At fixed class
parameters, domain, age cap and confidence, the sufficient row and site
counts are respectively \(O(\eta^{-2-1/\epsilon})\) and
\(O(\eta^{-2-2/\epsilon})\). These are sufficient costs for the stated
fresh-row protocol. The matching optimization in Theorem 2.4 concerns
the deterministic all-open history depth.

\subsubsection{8.3. Continuity for all-hole
events}\label{continuity-for-all-hole-events}

Let \(\theta,\theta'\) belong to the same fixed class \(\mathcal K\),
and set
\(d_w(\theta,\theta')=\sum_\ell w_\ell|\theta_\ell-\theta'_\ell|\).
Couple common Poisson atoms and independent difference atoms. At an
explored set \(U_s\), difference atoms hitting it have mean at most
\(\frac23|U_s|d_w\), because \(\ell/w_\ell\le2/3\). Before the first
discrepancy \(|U_s|\le|C|(s+1)\). Thus the probability of a first
discrepancy by row \(T\) is at most \(|C|T(T+1)d_w/3\), regardless of
target diameter.

For \(|C|\le T\), the two remainders lie in \([0,KT^{-\epsilon}]\), so
their difference costs at most \(KT^{-\epsilon}\). For \(|C|>T\), both
stationary probabilities are at most \(C_pT^{-\epsilon}\). Consequently,
with \(K_m=\max(K,C_p)\),

\[
\sup_{C\text{ finite}}|p_\theta(C)-p_{\theta'}(C)|
\le\min\{1,K_mT^{-\epsilon}+(2/3)T^3d_w\}.                 \tag{8.10}
\]

For \(0<d_w\le1\), choosing \(T=\lceil d_w^{-1/(3+\epsilon)}\rceil\)
gives

\[
\sup_{C\text{ finite}}|p_\theta(C)-p_{\theta'}(C)|
\le\min\{1,(K_m+16/3)d_w^{\epsilon/(3+\epsilon)}\}.          \tag{8.11}
\]

Equation (8.11) gives a Hölder continuity bound in the all-hole event
metric. Passing to arbitrary Boolean combinations can introduce growing
inclusion--exclusion factors, so this metric is weaker than total
variation of the entire infinite spatial field.

\subsection{9. Discussion}\label{discussion}

Finite local calibration, uniform tail control and retained physical
history play complementary roles in stationary prediction. Exact
agreement of local data leaves a stationary ambiguity; uniform
recovery-weighted tails characterize vanishing history truncation error;
a common moment budget gives its matching quantitative scale. Together,
Theorems 2.1, 2.2 and 2.4 identify what local observations determine,
what class information must supplement them, and how deep the all-open
history approximation must be.

The obstruction is generated by the recovery footprint of a long
catastrophe. An interval of length \(L\) with intensity of order
\(L^{-2}\) occupies space-time area of order \(L^2\) as it erodes.
Shorter atoms can compensate its contribution to every calibrated local
word and to the matched moments, while its stationary effect stays
finite. A common tail envelope controls precisely the recovery-weighted
mass that can escape to such lengths. Single-site error already detects
escaping old remnants; sufficiency then extends to every finite target
geometry.

The upper bound converts stationary spatial control into a physical-time
guarantee. Flux produces an integrable auxiliary boundary law, and
checkpoint comparison bounds the actual conditional increment kernels.
The auxiliary chain copies the one-time boundary marginals and couples
them to sums of independent comparison increments. A fixed-error
estimate feeds the shared one-source restart and remaining-time
induction, yielding constants uniform over the moment class. This is the
mechanism behind the matching saturation, minimum-length and time
regimes in (2.12).

The result connects established approximation ideas to an unknown-law
prediction problem. FFG's finite-clan construction controls
perfect-simulation truncation {[}FFG02, Sections 3--6{]}; here the
remainder assigns stationary all-hole probability to a cut source that
can survive forever. Complete-connection coupling uses temporal kernel
continuity {[}BFG99, CFF02{]}, whereas our rate follows from spatial
moment data. GLO compares Gibbs interactions with finite-range versions
{[}GLO10, Theorem 1{]}, and GGLO obtains coupling from arbitrary initial
configurations under a subcritical sketch condition and a uniform
positive lower bound on site clock rates {[}GGLO13, conditions
(5.1)--(5.2) and Theorem 3{]}. The present class criterion and matching
single-site lower bound quantify history approximation for a selected
stationary phase.

Sharpness concerns the deterministic depth of the all-open
physical-history truncation. The class supremum in (2.12) allows the
lower-bound law to change with the depth. Proposition 7.1 separately
quantifies spatial extrapolation to growing targets, and the fresh-row
protocol supplies explicit sample and site costs. Establishing valid
tail budgets from richer observations and finding matching total
prediction costs are concrete further questions. They concern what an
expanded observation contract can certify about unobserved
recovery-weighted mass and how efficiently that information can be used.

\subsection{Statements and
declarations}\label{statements-and-declarations}

\textbf{Competing interests.} The author is employed by a public fund
management institution in China. This research was conducted
independently and does not represent the views of the author's employer,
any fund, or any client. The study did not use non-public employer or
client information and does not constitute investment advice.

\textbf{Data and code.} The results are mathematical. Finite diagnostic
source and recorded output are packaged separately in
\texttt{reproducibility.zip} (directory \texttt{repro/}); these checks
do not replace the proofs. No empirical dataset or simulation of the
infinite stationary field is used.

\textbf{Generative AI and AI-assisted technologies.} During the
preparation of this work, the author used OpenAI GPT-6.1 Sol and xAI
Grok 4.7 to assist with literature synthesis, development of
argumentative and theoretical structure, expansion of the author's
propositions into manuscript drafts, and language revision. AI-assisted
mathematical checking and finite diagnostic code were also used. The
author retains responsibility for the research question, interpretation,
conclusions and final content. No AI tool or service is credited as an
author.

\subsection{References}\label{references}

{[}BFG99{]} X. Bressaud, R. Fernández and A. Galves (1999). Decay of
correlations for non-Hölderian dynamics. A coupling approach.
\emph{Electronic Journal of Probability} \textbf{4}, paper 3, 1--19.
\href{https://doi.org/10.1214/EJP.v4-40}{DOI};
\href{https://arxiv.org/pdf/math/9806132v1}{author text}.

{[}BHK06{]} J. van den Berg, O. Häggström and J. Kahn (2006). Proof of a
conjecture of N. Konno for the 1D contact process. \emph{IMS Lecture
Notes--Monograph Series} \textbf{48}, 16--23.
\href{https://doi.org/10.1214/074921706000000031}{DOI};
\href{https://arxiv.org/pdf/math/0608216v1}{author text}.

{[}BLMWY26{]} E. Bayraktar, F. Lu, M. Maggioni, R. Wu and S. Yang
(2026). Probabilistic cellular automata with local transition matrices:
Synchronization, ergodicity, and inference. \emph{Bernoulli}
\textbf{32}(2), 1073--1097.
\href{https://doi.org/10.3150/25-BEJ1892}{DOI};
\href{https://arxiv.org/pdf/2405.02928v4}{author version,
arXiv:2405.02928v4, 22 May 2025}.

{[}CK15{]} A. Carpentier and A. K. H. Kim (2015). Adaptive and minimax
optimal estimation of the tail coefficient. \emph{Statistica Sinica}
\textbf{25}(3), 1133--1144.
\href{https://doi.org/10.5705/ss.2013.272}{DOI};
\href{https://www3.stat.sinica.edu.tw/sstest/oldpdf/A25n316.pdf}{published
full text}.

{[}CFF02{]} F. Comets, R. Fernández and P. A. Ferrari (2002). Processes
with long memory: regenerative construction and perfect simulation.
\emph{Annals of Applied Probability} \textbf{12}(3), 921--943.
\href{https://doi.org/10.1214/aoap/1031863175}{DOI};
\href{https://arxiv.org/pdf/math/0009204v3}{author text}.

{[}DLL25{]} E. De Santis, K. Laxa and E. Löcherbach (2025). A new look
at perfect simulation for chains with infinite memory. Preprint,
arXiv:2510.24996v1, 28 October 2025.
\href{https://doi.org/10.48550/arXiv.2510.24996}{DOI};
\href{https://arxiv.org/pdf/2510.24996v1}{full text}.

{[}FFG02{]} P. A. Ferrari, R. Fernández and N. L. Garcia (2002). Perfect
simulation for interacting point processes, loss networks and Ising
models. \emph{Stochastic Processes and their Applications}
\textbf{102}(1), 63--88.
\href{https://doi.org/10.1016/S0304-4149(02)00180-1}{DOI};
\href{https://arxiv.org/pdf/math/9911162v3}{author text}.

{[}FKM18{]} S. Foss, T. Konstantopoulos and T. Mountford (2018). Power
Law Condition for Stability of Poisson Hail. \emph{Journal of
Theoretical Probability} \textbf{31}(2), 684--704. Published online 24
November 2016. \href{https://doi.org/10.1007/s10959-016-0723-3}{DOI};
\href{https://arxiv.org/pdf/1410.0911v2}{author text}.

{[}GLO10{]} A. Galves, E. Löcherbach and E. Orlandi (2010). Perfect
simulation of infinite range Gibbs measures and coupling with their
finite range approximations. \emph{Journal of Statistical Physics}
\textbf{138}(1--3), 476--495. Published online 1 December 2009.
\href{https://doi.org/10.1007/s10955-009-9881-3}{DOI};
\href{https://arxiv.org/pdf/0904.1845v3}{author text}.

{[}GGLO13{]} A. Galves, N. L. Garcia, E. Löcherbach and E. Orlandi
(2013). Kalikow-type decomposition for multicolor infinite range
particle systems. \emph{Annals of Applied Probability} \textbf{23}(4),
1629--1659. \href{https://doi.org/10.1214/12-AAP882}{DOI};
\href{https://arxiv.org/pdf/1008.2740v3}{published reprint}.

{[}GKM26{]} P. Gracar, M. Korfhage and P. Mörters (2026). Robustness in
the Poisson Boolean model with convex grains. Preprint,
arXiv:2410.13366v2, 12 October 2026; first posted 17 October 2024.
\href{https://doi.org/10.48550/arXiv.2410.13366}{DOI};
\href{https://arxiv.org/pdf/2410.13366v2}{full text}.

{[}GT22{]} P. Gács and I. Törmä (2022). Stable Multi-Level Monotonic
Eroders. \emph{Theory of Computing Systems} \textbf{66}(1), 322--353.
Published online 26 October 2021.
\href{https://doi.org/10.1007/s00224-021-10061-w}{DOI and full text};
\href{https://arxiv.org/pdf/1809.09503v1}{author text}.

{[}H26a{]} HUANG Man (2026). An exact moment criterion for survival
under renewed spatial catastrophes. \emph{Zenodo preprint}, Version 1, 3
November 2026. \href{https://doi.org/10.5281/zenodo.23911961}{Version
DOI}.

{[}H26b{]} HUANG Man (2026). Finite-preparation response under
heavy-tailed catastrophes: exact amplitudes and separation from Poisson
coverage. \emph{Zenodo preprint}, Version 1, 3 November 2026, with
Online Resource 1: Effective threshold supplement.
\href{https://doi.org/10.5281/zenodo.23912425}{Version DOI}.

{[}JK26{]} B. Jahnel and J. Köppl (2026). Restriction and mixing
properties of interacting particle systems with unbounded range.
Preprint, \href{https://arxiv.org/abs/2603.21817v1}{arXiv:2603.21817v1};
\href{https://arxiv.org/pdf/2603.21817v1}{full text}.

{[}LP18{]} G. Last and M. Penrose (2018). \emph{Lectures on the Poisson
Process}. Cambridge University Press, Institute of Mathematical
Statistics Textbooks 7.
\href{https://doi.org/10.1017/9781316104477}{DOI};
\href{https://stoch.math.kit.edu/img/Last/lastpenrose2017.pdf}{author
version, 21 August 2017};
\href{https://assets.cambridge.org/97811070/88016/frontmatter/9781107088016_frontmatter.pdf}{publisher
copyright page}.

{[}MW24{]} T. Mountford and Z. Wang (2024). Stable systems with power
law conditions for Poisson hail. \emph{Advances in Applied Probability}
\textbf{56}(1), 315--353. Published online 22 August 2023.
\href{https://doi.org/10.1017/apr.2023.23}{DOI};
\href{https://arxiv.org/pdf/2102.07406v2}{author text}.

{[}SST25{]} J. M. Swart, R. Szabó and C. Toninelli (2025). Peierls
bounds from random Toom contours. Preprint, arXiv:2501.09660v1, 16
January 2025. \href{https://doi.org/10.48550/arXiv.2501.09660}{DOI};
\href{https://arxiv.org/pdf/2501.09660v1}{full text}.

\subsection{Appendix A. Conditional correlation, positive phase and
spatial tree
comparison}\label{appendix-a.-conditional-correlation-positive-phase-and-spatial-tree-comparison}

For the nonzero intensity sequence in the main text, write
\(\varrho=\sum_\ell\theta_\ell\), \(\nu_\ell=\theta_\ell/\varrho\),
\(A_*=\sum_\ell\nu_\ell w_\ell\), and \(c=\varrho A_*=\chi_\theta\).
Thus \(S_1=\sum_\ell\ell\nu_\ell<\infty\). The point-hit rate defined in
Section 2.1 is \(\lambda_\theta=\varrho S_1\). In last-row interpolation
formulas, \(\alpha\) is a scalar intensity ranging from zero to
\(\varrho\); it is distinct from the fixed primitive intensity sequence.
We suppress the subscript of the selected stationary law, write
\(H^*=H_\theta\), \(u=1-\beta\), and set \(V(r)=w_r\). The zero law is
handled directly in Section 2.

The conditional path-resampling construction is adapted from
{[}BHK06{]}. The interval-specific insertion, phase and tree arguments
shared with the companion manuscripts are reproduced below.

\subsubsection{A.1. Conditional negative
association}\label{a.1.-conditional-negative-association}

\textbf{Lemma A.1.} At every finite time, conditional on the origin
being open, bounded increasing functions depending on finitely many hole
coordinates strictly to its left and strictly to its right are
negatively correlated. In a finite model, the statement allows arbitrary
independent type-dependent probabilities. In the infinite model used
here, the type means in a finite history are bounded by
\(\varrho\nu_r\), including a final row of intensity \(\alpha\nu_r\)
with \(0\le\alpha\le\varrho\).

\textbf{Proof.} First restrict to finitely many interval types in a
finite slab containing the relevant backward cones. Set \(Y_e=1\) when
disaster type \(e\) is absent. The variables are independent with
parameters strictly between zero and one. The bottom row is fully
occupied. Let \(\Gamma\) be the event that a path reaches terminal site
0, and let \(\mu\) be the product law conditioned on \(\Gamma\).

The pointwise minimum and maximum of two allowed paths are still
allowed: their increments remain in \(\{0,1\}\). For open paths these
operations choose an already open site in each row. Every configuration
in \(\Gamma\) therefore has a leftmost path \(L\) and a rightmost path
\(R\) to 0. For a specified path \(\pi\), a connected disaster interval
in its row is strictly left of \(\pi\), intersects \(\pi\), or is
strictly right of \(\pi\). Denote these disjoint type sets by
\(\mathcal L_\pi,\mathcal C_\pi,\mathcal R_\pi\).

Define a right update by resampling the variables in \(\mathcal R_L\)
from their original independent laws. This leaves \(L\) unchanged.
Indeed, if a new path \(p\) appeared partly to the left of \(L\), then
\(\min(p,L)\) would have been open before the update, because strictly
right types cannot affect it. This contradicts leftmostness. Moreover,
the event \(L=\pi\) depends only on
\(\mathcal L_\pi\cup\mathcal C_\pi\): existence of a path further left
can be tested among paths everywhere at or left of \(\pi\). Conditional
on the remaining variables and \(L\), the right variables retain their
product distribution. The right update thus preserves \(\mu\).
Resampling \(\mathcal L_R\) analogously preserves \(R\) and \(\mu\).

Alternating these kernels gives a finite irreducible, aperiodic chain.
To verify irreducibility, set all resampled variables to 1 in a complete
right-then-left step, an event of positive probability. After the right
step the vertical path at 0 is open: any interval hitting it either hits
the old leftmost path and was already absent, or is strictly to its
right and has just been removed. The vertical path is the largest
allowed path to 0. The left step then removes every remaining disaster
strictly to its left; all other types are already absent. Thus every
state can reach the all-1 state. Since \(\mu\) is invariant and has full
support on \(\Gamma\), there can be no transient states or another
closed class. Self-loops have positive probability.

Define a comparison between two configurations in \(\Gamma\) by
\(\widehat\omega\preceq\omega\) if (i) \(\widehat L\le L\) and
\(\widehat R\le R\) rowwise, (ii) \(\widehat Y_e\ge Y_e\) for types
strictly left of \(\widehat L\), and (iii) \(\widehat Y_e\le Y_e\) for
types strictly right of \(R\). No ordering is imposed on the remaining
variables. This is the interval-type version of the comparison in
{[}BHK06, Section 3.1{]}. For a fixed absence vector \(y\), write the
updates explicitly as

\[
\begin{aligned}
(T_R^yY)_e&=\begin{cases}y_e,&e\in\mathcal R_{L(Y)},\\Y_e,&e\notin\mathcal R_{L(Y)},\end{cases}\\
(T_L^yY)_e&=\begin{cases}y_e,&e\in\mathcal L_{R(Y)},\\Y_e,&e\notin\mathcal L_{R(Y)}.\end{cases}
\end{aligned}
\]

The same vector \(y\) is used for the two configurations; each
configuration selects its own resampling set.

A common right update preserves the comparison. Write
\(\alpha=\widehat L\le L=\gamma\) and let \(p\) be open after the update
in \(\widehat\omega\). We check \(q=\max(p,\gamma)\) row by row in the
updated \(\omega\). At a site of \(\gamma\), every covering type is
absent because \(\gamma\) remains open. At a site \(p_t>\gamma_t\), a
covering interval either intersects \(\gamma_t\), in which case it is
absent in \(\omega\), or has its entire interval strictly right of
\(\gamma_t\). In the latter case it is selected in both configurations
and receives the same entry \(y_e\); openness of \(p\) forces that entry
to be 1. Connectedness of the interval exhausts these cases. Thus \(q\)
is open, proving the order of the new rightmost paths. The leftmost
paths are unchanged. Types strictly left of \(\alpha\) are unchanged in
both configurations. A type strictly right of the new rightmost path in
\(\omega\) is also strictly right of \(\gamma\) and \(\alpha\), so it
was selected in both configurations and now has equal values. These
observations verify all three comparison conditions after the right
update.

For a common left update, set \(\alpha=\widehat R\le R=\gamma\). Given a
path \(p\) open after the update in \(\omega\), check
\(q=\min(p,\alpha)\) in the updated \(\widehat\omega\). At a site of
\(\alpha\), all covering types are absent. At a site \(p_t<\alpha_t\), a
covering interval either meets \(\alpha_t\) and is absent in
\(\widehat\omega\), or is strictly left of both \(\alpha_t\) and
\(\gamma_t\) and receives the same entry \(y_e\). This proves that \(q\)
is open and orders the new leftmost paths. The rightmost paths are
unchanged. Every type strictly left of the new \(\widehat L\) is
strictly left of both old rightmost paths, so it was identically
resampled. Types strictly right of \(\gamma\) are unchanged in both
configurations. Hence this update also preserves all three conditions,
including when the two selected type sets differ.

For a single right update from identical input configurations,
decreasing the resampled absence variables adds only right-side
disasters. The old leftmost path stays open, and the new rightmost path
can only move left; all types beyond the larger rightmost path have the
required absence order, while types left of the common leftmost path are
unchanged. This establishes the comparison after that update. For a
single left update, increasing the resampled absences adds only
left-side open paths; the rightmost path stays fixed and the leftmost
path can only move left, with the required order on the two outer type
sets. The common-update preservation just proved propagates either
comparison through subsequent updates. Finally, if
\(\widehat\omega\preceq\omega\), every path to a terminal \(x<0\) open
in \(\omega\) yields an open path in \(\widehat\omega\) by taking its
minimum with \(\widehat L\). An interval covering a strictly left point
either intersects \(\widehat L\) or belongs to its strictly left type
set, where condition (ii) applies. Terminal reachability on the left
therefore increases, while reachability on the right decreases by the
corresponding maximum construction and condition (iii).

Realize the resampling chain on a product space by sampling arrays
\(Y^R_{k,e}\) and \(Y^L_{k,e}\) in advance for every update index \(k\)
and every retained interval type \(e\). Use an entry only when its type
belongs to the currently selected resampling set; otherwise ignore it.
All these entries are independent with the original type-specific
absence probabilities. If one entry is changed, the two chains have
identical histories before its update. At that update either the entry
is ignored in both chains or the single-update comparison established
above applies. Every subsequent common update preserves that comparison,
even when the two resampling sets differ. Thus, after any fixed number
of updates, every left increasing hole functional is decreasing in the
left-update entries and increasing in the right-update entries. Right
increasing functionals have the opposite signs. Complementing the
right-update entries places the first functional and the negative of the
second in the same coordinatewise decreasing class. The product-measure
association inequality gives their nonnegative covariance, equivalently
the desired negative correlation. A direct proof for the type-dependent
parameters used here is given below. Start at the all-1 configuration
and let the finite conditional chain converge to \(\mu\) to obtain the
asserted conditional inequality.

For the infinite model, first fix the time and the finite terminal
coordinates of the functions. Their backward cones are finite. Remove
types of length greater than \(K\); the total mean of omitted types
intersecting the cones is at most a constant times
\(\varrho T\sum_{r>K}\nu_r(r+C)\), which tends to zero by
\(S_1<\infty\). The conditional event has probability at least that of
an open vertical path, \(e^{-\varrho TS_1}>0\). Thus the conditional
inequality passes to the limit. Deterministic absence variables can be
removed or obtained by parameter limits. The same argument applies to
the stated type-dependent parameters and last-row interpolation.
\(\square\)

The product-measure correlation bound follows by induction over
independent Bernoulli coordinates. For bounded increasing \(F,G\),
condition on the last coordinate \(Y\): the total covariance is
\(\mathbb E\operatorname{Cov}(F,G\mid Y)+\operatorname{Cov}(\mathbb E[F\mid Y],\mathbb E[G\mid Y])\).
The first term is nonnegative by induction; the second is
\(p(1-p)\Delta F\Delta G\ge0\), where \(p=\Pr(Y=1)\) and
\(\Delta F=\mathbb E[F\mid Y=1]-\mathbb E[F\mid Y=0]\), with
\(\Delta G\) defined similarly. Negating one function gives the
opposite-monotonicity form. The argument permits different parameters at
different coordinates.

The proof adapts the extremal-path resampling strategy of {[}BHK06{]} to
connected interval errors. For a disconnected error closing \(\{-1,1\}\)
with probability \(1/2\) while leaving 0 open, the two side-hole
indicators have joint probability \(1/2\) and product of marginals
\(1/4\). The conclusion is therefore false for arbitrary spatially
correlated row errors.

\subsubsection{A.2. Finite-history phase
construction}\label{a.2.-finite-history-phase-construction}

\textbf{Lemma A.2 (full insertion count).} In a translation-invariant
hole field \(F\), insert \([0,r-1]\). Let \(L_z\) be the closed run
immediately to the left of \(z\), and \(R_r\) the closed run beginning
at \(r\). All indicator-weighted run expressions in this appendix are
interpreted by restriction: \(\mathbf1_A Y\) equals \(Y\) on \(A\) and
zero off \(A\), including when run lengths in \(Y\) are infinite off
\(A\). In particular, each summand below is zero when \(z\in F\). The
count is initially allowed to be infinite; under the hypotheses stated
below, (A2) establishes its integrability. The number of newly closed,
nonempty finite intervals is

\[
\Delta_r(F)=\sum_{z=0}^{r-1}\mathbf{1}_{\{z\notin F\}}(L_z+1)(r-z+R_r). \tag{A1}
\]

Every newly closed interval has a unique first previously open point
\(z\). Its left endpoint has \(L_z+1\) choices and its right endpoint
has \(r-z+R_r\) choices.

Assume \(u_F=\Pr(0\notin F)>0\) and the conditional inequality of Lemma
A.1. If \(h_k(F)\) is the \(k\)-interval closure probability and
\(\zeta=\lim_k h_k(F)\), boundary tail sums give

\[
\mathbb E[\mathbf{1}_{\{z\notin F\}}(L_z+1)]=u_F+\beta_F-\zeta\le1.
\]

For \(d=r-z\), split \(\{z\notin F,[r,r+b-1]\subset F\}\) by the last
open site in \([z,r-1]\), discard other restrictions, and sum over
\(b\ge1\). Each of the \(d\) possible boundary sites contributes at most
\(\beta_F-\zeta\), so

\[
\mathbb E[\mathbf{1}_{\{z\notin F\}}R_r]\le d\beta_F,\qquad
\mathbb E[\mathbf{1}_{\{z\notin F\}}(d+R_r)]\le d.
\]

Conditional negative association, followed by bounded truncation and
monotone convergence, now yields

\[
\mathbb E\Delta_r(F)\le V(r)/u_F. \tag{A2}
\]

\textbf{Lemma A.3 (finite-history bound).} If \(c\le1/32\), then

\[
\sup_t\beta_t\le\frac{1-\sqrt{1-8c}}2<\frac12. \tag{A3}
\]

\textbf{Proof.} Use the last-row interpolation field

\[
F_{t,\alpha}=E(H_t)\cup D^{(\alpha)},\qquad 0\le\alpha\le\varrho,
\]

where the first \(t\) rows have intensities \(\varrho\nu_r\) and the
last row has intensities \(\alpha\nu_r\). It is exactly a finite-history
process of Lemma A.1 with non-identical type parameters; its open
density is at least \(u_{t+1}>0\).

Work first on the infinite integer line with only lengths \(r\le K\)
retained. This model remains translation invariant. A fixed finite
observation and its derivative involve finitely many retained types in a
backward cone of this spatially translation-invariant model. Define
\(\phi_M(F,x)=\sum_{j=1}^M\mathbf{1}_{\{[x,x+j-1]\subset F\}}\). Poisson
differentiation of the last row, followed by translation mass counting
on this infinite-line law, gives

\[
\frac{d}{d\alpha}\mathbb E\phi_M(F_{t,\alpha},0)
=\sum_r\nu_r\,\mathbb E\Delta_{r,\le M}(F_{t,\alpha})
\le A_*/u_{t+1}. \tag{A4}
\]

Here \(\Delta_{r,\le M}\) counts new intervals of length at most \(M\).
The same upper bound holds for all \(K\) since removal of long disasters
only increases openness. Integrate over \(\alpha\) and let
\(K\to\infty\) by bounded local convergence. Then let \(M\to\infty\) in
the nonnegative insertion increments. Starting from zero, induction
proves that \(\Phi_t:=\sum_{j\ge1}h_{j,t}<\infty\) for each finite
\(t\): erosion does not increase it, and each row adds at most
\(c/u_{t+1}\). Since erosion replaces \(h_{j,t}\) by \(h_{j+1,t}\),

\[
\Phi_{t+1}-\Phi_t\le c/u_{t+1}-\beta_t. \tag{A5}
\]

Adding past rows makes the hole marginals larger, so \(\beta_t\) is
nondecreasing. A single new row gives \(\beta_{t+1}\le\beta_t+q\) with
\(q=1-e^{-\varrho S_1}\le c\). Independent time-block concatenation
gives \(u_{a+b}\ge u_a u_b\): choose, by a fixed rule using only the
last \(a\) rows, an open path to 0 and its initial site \(z\) when one
exists. The first \(b\) rows reach that site with probability \(u_b\),
independently. The shared boundary row is checked by the first block
only. Thus \(\beta_{a+b}\le\beta_a+\beta_b\).

Summing this inequality over complementary time indices, and summing
(A5) while retaining \(\Phi_T\ge0\), gives

\[
\frac{T-1}{2}\beta_T\le\sum_{t<T}\beta_t\le Tc/u_T,
\qquad \beta_T(1-\beta_T)\le\frac{2T}{T-1}c\le4c\quad(T\ge2). \tag{A6}
\]

If \(T\) is the first crossing of \(1/2\), then
\(1/2\le\beta_T\le1/2+c\). Its product with \(1-\beta_T\) is at least
\(1/4-c^2\ge255/1024>1/8\ge4c\), contradicting (A6). Hence the crossing
never occurs. Taking \(T\to\infty\) in the sharper version of (A6) gives
\(\beta(1-\beta)\le2c\) on the small branch, proving (A3). The constant
\(1/32\) supplies a uniform positive-density regime. \(\square\)

\subsubsection{A.3. Stationary flux}\label{a.3.-stationary-flux}

The stationary field is a translation-equivariant measurable function of
the independent columns of marked Poisson variables, hence is spatially
ergodic. Equation (A3) implies \(u>0\), so it has no all-closed
component and \(h_j\to0\). A stationary field cannot have a closed
half-line with a finite endpoint at positive probability: the events
specifying its unique endpoint are disjoint translates with equal
probabilities. Thus closed runs are finite almost surely. The
interpolation fields \(F_\alpha=E(H^*)\cup D^{(\alpha)}\) are coupled
below \(F_\varrho\), which has law \(H^*\); they inherit this property
and have open densities \(u_\alpha\ge u\).

\textbf{Lemma A.4 (local stationary interpolation).} Let
\(\Delta_{r,j}(F)\) count new closed intervals of length \(j\) after
inserting \([0,r-1]\). Only the \(r+j-1\) windows intersecting the
insertion can change, so

\[
0\le\Delta_{r,j}(F)\le r+j-1.
\]

For fixed \(j\), this bound is integrable under \(\nu\) by
\(S_1<\infty\). Approximate \(H^*\) by finite histories and truncated
lengths. Each local insertion difference converges and is bounded by the
same integrable envelope. Dominated convergence passes the last-row
interpolation to stationarity, giving

\[
q_j:=h_j-h_{j+1}=\int_0^\varrho\sum_r\nu_r\mathbb E\Delta_{r,j}(F_\alpha)\,d\alpha. \tag{A7}
\]

The conditional inequality also passes to these fields from Lemma A.1,
since their open densities are bounded below by \(u>0\).

In a stationary field with \(h_j(F)\to0\), the boundary tail identity
sharpens to \(\mathbb E[\mathbf{1}_{\{z\notin F\}}L_z]=\beta_F\).
Substituting it in (A1) yields

\[
\mathbb E\Delta_r(F)=V(r)+\sum_{z=0}^{r-1}\mathbb E[\mathbf{1}_{\{z\notin F\}}(L_z+1)R_r]\ge V(r).
\]

For the interpolation fields under consideration, \(h_j(F)\to0\).
Combining the identity with (A2) and summing (A7) by Tonelli gives

\[
\beta=\int_0^\varrho\sum_r\nu_r\mathbb E\Delta_r(F_\alpha)\,d\alpha,
\qquad c\le\beta\le c/u. \tag{A8}
\]

The inequality \(\beta<1/2\) selects the small root of
\(\beta(1-\beta)\le c\), giving \(\beta\le(1-\sqrt{1-4c})/2\). Also
\(\beta\le2c\) and \(\beta-c\le\beta^2\le4c^2\). The phase bound (A3)
determines the branch used in the stationary flux inequality.

\subsubsection{A.4. Branching comparison and the spatial tail
bound}\label{a.4.-branching-comparison-and-the-spatial-tail-bound}

Put \(q_0=u\) and \(q_j=h_j-h_{j+1}\) for \(j\ge1\). This is a
probability mass function on the nonnegative integers; let \(Q\) have
this law, so \(\Pr(Q\ge k)=h_k\). For an interpolation field \(F\),
define \(h^F_0=1\) and \(q^F_a=h^F_a-h^F_{a+1}\) for \(a\ge0\). This is
also the probability that a site is open and the closed run immediately
to its left has length at least \(a\).

Assign each new interval of length \(j\) in (A1) to its first old open
point \(z\). Let its left and right endpoint distances from \(z\) be
\(a,b\) with \(a+b=j-1\), and put \(d=r-z\). If \(b<d\), its right
requirement is automatic. If \(b\ge d\), partition by the last old open
site in \([z,r-1]\) and discard additional restrictions. Both cases give

\[
\Pr(z\notin F,\ d+R_r\ge b+1)\le\sum_{i=0}^{\min(d-1,b)}q^F_{b-i}.
\]

Conditional negative association separates the left run event from this
right requirement. Summing over endpoints and \(z\) gives

\[
\mathbb E\Delta_{r,j}(F)\le\frac1{u_F}\sum_{i=0}^{r-1}(r-i)(q^F*q^F)_{j-1-i}, \tag{A9}
\]

with negative subscripts zero. In the coupling
\(F_\alpha\subset F_\varrho\), \(Q_\alpha\) is stochastically bounded by
\(Q\). Applying this stochastic domination to tails, sum (A7) over
\(j\ge k\) and use (A9) to obtain

\[
h_k\le\frac\varrho u\sum_r\nu_r\sum_{i=0}^{r-1}(r-i)\Pr(Q_1+Q_2+i\ge k-1). \tag{A10}
\]

Here \(Q_1,Q_2\) are independent auxiliary copies of \(Q\). Define \(I\)
by

\[
\Pr(I=i)=\frac{\sum_r\nu_r(r-i)_+}{A_*},\qquad
\Pr(I\ge m)=A_{m+1}/A_*.
\]

With \(a=c/u\), (A10) says \(Q\le_{\mathrm{st}} B(1+I+Q_1+Q_2)\), all
variables on the right independent and \(B\) Bernoulli with parameter
\(a\). Iterate the distributional upper map on a binary tree. The chance
of any active leaf at depth \(n\) is at most \((2a)^n\). On its
complement the depth-\(n\) comparison no longer depends on the leaf
copies of \(Q\). Since \(2a<1\), this proves

\[
Q\le_{\mathrm{st}}X=\sum_{i=1}^J W_i,\qquad W=1+I,
\]

where \(J\) is the number of successful nodes, success having
probability \(a\) and producing two children. The costs are independent
of the tree, and

\[
\Pr(J=j)=\mathrm{Catalan}(j)a^j(1-a)^{j+1}\le(4a)^j,
\qquad \mathbb EJ=\frac a{1-2a}. \tag{A11}
\]

Here \(A_j=\sum_{r\ge j}\nu_r(r-j+1)(r-j+2)/2\), so the positive cost
\(W=1+I\) has tail \(A_\theta(j)/\chi_\theta\). The tree therefore has
exactly the law in Lemma 4.1. Root inactivity gives \(h_1\le c/u\); no
subexponential assumption is needed for this comparison.

\subsection{Appendix B. Compression and deterministic checkpoint
comparison}\label{appendix-b.-compression-and-deterministic-checkpoint-comparison}

In B.1 retain Appendix A's normalization \(\theta_r=\varrho\nu_r\). In
B.2 all independent type parameters may vary deterministically by row
and type.

\subsubsection{B.1. Compression of a finite
target}\label{b.1.-compression-of-a-finite-target}

For a finite target \(U=\{x_1<\cdots<x_q\}\) and a gap
\(x_{i+1}-x_i\ge2\), let \(U'\) shift the right suffix one site to the
left. We prove \(p_t(U')\ge p_t(U)\) and hence \[
p_t(U)\le p_t(\{0,\ldots,q-1\}),\qquad p_\varrho(U)\le h_{\varrho}(|U|).
\tag{B1}
\] The one-row statement needed for the induction is an order on
survivor ranks. A set function \(f\) is supermodular if
\(f(A\cup C)+f(A\cap C)\ge f(A)+f(C)\). On a finite rank set, the
disaster row is a pure-death chain with generator \[
(\mathcal L_Uf)(S)=\varrho\sum_r\nu_r\sum_{\ell\in\mathbb Z}
[f(S\setminus J_{r,\ell}(U))-f(S)],
\quad J_{r,\ell}(U)=\{j:\ell\le x_j<\ell+r\}.
\] Its total rate on every nonempty state is at most
\(\varrho|S|S_1<\infty\).

Fix \(S\) and expand \(F(A)=f(S\setminus A)\) in Boolean Möbius
coefficients. The number of length-\(r\) origins covering every member
of a nonempty rank subset \(T\) is \((r-x_{\max T}+x_{\min T})_+\).
Compression changes this number by one exactly when \(T\) crosses the
gap and its original diameter is at most \(r\). Group the coefficients
by their extreme ranks \(j\le i<k\). The intermediate-rank Möbius sum
becomes a mixed difference on the survivor set outside \([j,k]\). Thus
\[
\begin{aligned}
(\mathcal L_{U'}-\mathcal L_U)f(S)
=\varrho\sum_{\substack{j,k\in S\\j\le i<k}}\overline\nu_{x_k-x_j}
\big[&f(T_{jk})+f(T_{jk}\cup\{j,k\})\\
&-f(T_{jk}\cup\{j\})-f(T_{jk}\cup\{k\})\big]\ge0,
\end{aligned}
\tag{B2}
\] where \(T_{jk}=S\setminus[j,k]\) in rank coordinates and
\(\overline\nu_d=\sum_{r\ge d}\nu_r\). Deleting a fixed set of ranks
preserves supermodularity, so each row semigroup preserves it. Write
\(P_U(s)=\exp(s\mathcal L_U)\) for the semigroup on rank subsets, where
\(s\) is the Poisson exposure parameter and one fresh row corresponds to
\(s=1\). Duhamel's formula gives \[
(P_{U'}(1)-P_U(1))f
=\int_0^1P_{U'}(s)(\mathcal L_{U'}-\mathcal L_U)P_U(1-s)f\,ds\ge0.
\] The inner semigroup preserves supermodularity, (B2) gives a
nonnegative function, and the outer semigroup preserves nonnegativity.
Thus every supermodular function has larger expectation under the
compressed one-row survivor law.

Induct on physical time, proving the single-gap inequality
simultaneously for every finite target and every admissible gap, with no
restriction on target cardinality. At time \(t=0\),
\(p_0(\varnothing)=1\) and \(p_0(A)=0\) for nonempty \(A\); compression
preserves emptiness, so the claim holds. Assume the claim at time \(t\).
The function \(p_t(A)=\Pr(A\subset H_t)\) is decreasing and
supermodular. Put \(\Psi(A)=A\cup(A-1)\). The function
\(F_U(S)=p_t(\Psi(U_S))\) is supermodular, because \(\Psi\) preserves
unions and \(\Psi(U_{S\cap T})\subset\Psi(U_S)\cap\Psi(U_T)\). For fixed
surviving ranks \(S\), put \(L=U_S\cap(-\infty,x_i]\) and
\(R=U_S\cap[x_{i+1},\infty)\), so \(U'_S=L\cup(R-1)\). If either part is
empty, the predecessor targets are translates. Otherwise write
\(\ell=\max L\), \(r=\min R\), \(d=r-\ell\ge2\), \(A=\Psi(L)\) and
\(B=\Psi(R)\). Then \[
\Psi(U_S)=A\cup B,\qquad \Psi(U'_S)=A\cup(B-1),
\qquad \max A=\ell,\quad\min B=r-1.
\] If \(d\ge3\), the separating distance between \(A\) and \(B\) is
\(d-1\ge2\); shifting \(B\) left by one is a permitted gap compression,
so the time-\(t\) induction hypothesis compares the two predecessor
probabilities. If \(d=2\), the shifted pieces meet at \(\ell\). Delete
the preimage of this duplicated requirement and set \[
C_0=A\cup(B\setminus\{\ell+1\}).
\] The remaining right piece is nonempty, starts at \(r=\ell+2\), and
has separating distance two from \(A\). Compressing it by one gives
exactly \(A\cup(B-1)\), because the removed point would shift to
\(\ell\in A\). The induction hypothesis and decreasingness under target
inclusion give \[
p_t(\Psi(U'_S))\ge p_t(C_0)\ge p_t(\Psi(U_S)).
\] Thus the predecessor probabilities compare pointwise for every \(S\),
including internal gaps and deleted ranks. This is the predecessor
comparison used in {[}H26b, Appendix B.1{]}. Let
\(\mathcal S_U,\mathcal S_{U'}\) be the surviving rank sets under the
two respective fresh-row laws, and put \(F_{U'}(S)=p_t(\Psi(U'_S))\).
The kill-before-expansion recursion gives \[
p_{t+1}(U)=\mathbb E_Dp_t(\Psi(U\setminus D))
=\mathbb E F_U(\mathcal S_U).
\] The pointwise predecessor comparison, followed by the one-row order
applied to the supermodular function \(F_U\), yields \[
p_{t+1}(U')=\mathbb E F_{U'}(\mathcal S_{U'})
\ge\mathbb E F_U(\mathcal S_{U'})
\ge\mathbb E F_U(\mathcal S_U)=p_{t+1}(U).
\] This proves the time-\(t+1\) claim for every finite target and closes
the induction. Iterated gap closure and the increasing remote-past limit
prove (B1). The one-row order applied to
\(\mathbf1_{\{S=\varnothing\}}\) gives the single Boolean-row
full-coverage comparison. The argument also applies to every length
truncation.

\subsubsection{B.2. Conditioning on a deterministic
checkpoint}\label{b.2.-conditioning-on-a-deterministic-checkpoint}

\textbf{Lemma B.1 (checkpoint comparison).} Consider a finite time slab
with increments \(0,1\), a fully open initial row and independent
absence variables for finitely many connected interval types. Fix a
checkpoint row \(r\) and an integer \(c\). A constrained path has
coordinate at most \(c\) at row \(r\). Let \(H^0,H^c\) be the terminal
hole sets for unrestricted and constrained paths, coupled by the same
types. At a deterministic terminal site \(z\), put
\(A_z=\{z\notin H^0\}\) and \(O_z=\{z\notin H^c\}\). If \(\Pr(O_z)>0\),
then:

\begin{enumerate}
\def\labelenumi{(\roman{enumi})}
\item
  On \(O_z\), the two fields agree strictly left of \(z\).
\item
  Given \(O_z\), increasing functions of constrained holes strictly left
  and strictly right of \(z\) are negatively correlated.
\item
  If \(f\) is a bounded increasing function of unrestricted holes
  strictly left of \(z\), then
\end{enumerate}

\[
\mathbb E[f(H^0)\mid O_z]\le\mathbb E[f(H^0)\mid A_z].      \tag{B3}
\]

If \(Z\) is the rightmost constrained open site and \(\Pr(Z=z)>0\), then

\[
\mathbb E[f(H^0)\mid Z=z]\le\mathbb E[f(H^0)\mid A_z].      \tag{B4}
\]

The statements pass to the infinite interval-type model at a fixed
finite time whenever \(\sum_\ell\ell\theta_\ell<\infty\), and to
increasing all-open prehistories when the limiting conditioning
probabilities are positive.

\textbf{Proof.} Work in a finite spatial slab containing every backward
cone used in the observations. Initially take all type parameters
strictly between zero and one. If an unrestricted open path ends at
\(y<z\) and a constrained open path ends at \(z\), their minimum is a
constrained open path ending at \(y\). Both increments and the
checkpoint restriction are preserved. This proves (i).

For (ii), condition on existence of a constrained path to \(z\).
Resample types strictly right of its leftmost path, and then types
strictly left of its new rightmost path, exactly as in Lemma A.1. Each
conditional kernel preserves the conditioned product measure: the
extremal path is unchanged, and specifying it reads only the types on
its other side and crossing it. Minima and maxima preserve the
checkpoint, so the common-update comparison in Lemma A.1 is unchanged.

We check the irreducibility step with the constraint included. If the
terminal row is \(n\), the greatest feasible all-absent path to \(z\) is

\[
\pi_s=\min\{z,c+(s-r)_+\},\qquad 0\le s\le n.             \tag{B5}
\]

Feasibility gives \(z\le c+n-r\). Before the checkpoint every feasible
path lies below both \(z\) and \(c\); after it, it lies below both \(z\)
and \(c+s-r\). Thus every constrained path is below \(\pi\). In a
right-then-left update, force every selected absence variable to one.
After the right update \(\pi\) is open: an interval hitting it either
crosses the old leftmost path and was absent already, or lies strictly
to its right and was cleared. The rightmost path is now \(\pi\). The
left update clears every remaining type strictly left of it. Types
crossing \(\pi\) are absent and those strictly right were already
cleared. Hence the all-absent state is reachable. The conditional
invariant measure has full support, so the finite chain is irreducible;
positive self-loops give convergence.

For clarity, the common comparison orders both extremal paths leftward,
the absence variables upward strictly left of the hatted leftmost path,
and downward strictly right of the unhatted rightmost path. For a common
right update, a hatted path \(p\) maps to \(\max(p,L)\) in the other
configuration. A covering type at a point right of \(L\) either
intersects \(L\), and is absent, or is strictly right of both leftmost
paths, and is identically resampled. This orders the rightmost paths;
the leftmost paths stay fixed. Types beyond the new rightmost path were
identically resampled, and types left of the old hatted leftmost path
were untouched. A common left update uses \(\min(p,\widehat R)\) and the
same interval dichotomy, preserving all three orders. The checkpoint is
preserved in both path operations.

Increasing a left-update absence entry moves the configuration left in
this comparison; decreasing a right-update entry has the same effect.
Terminal left-hole functions then decrease in left-update entries and
increase in right-update entries, with opposite signs on the right.
Independent pre-sampled update arrays, product association and
convergence of the conditional chain prove (ii), just as in Lemma A.1.

For (iii), instead run the unrestricted conditional chain given \(A_z\)
and let \(P\) be its leftmost path to \(z\). On \(A_z\), a constrained
path exists if and only if \(P_r\le c\). This event increases in
left-update absence entries and decreases in right-update entries,
opposite to the monotonicities of a left increasing hole function.
Product association therefore yields

\[
\mathbb E[f\mathbf1_{\{P_r\le c\}}\mid A_z]
\le\mathbb E[f\mid A_z]\Pr(P_r\le c\mid A_z).
\]

Division proves (B3). On \(O_z\), part (i) identifies \(f(H^0)\) with
its constrained version. The edge event adds only the right increasing
hole event \([z+1,c+n-r]\subset H^c\). Apply (ii), then (B3), to obtain
(B4). Empty right intervals impose no additional condition.

For infinitely many types at a fixed time and fixed terminal
coordinates, truncate lengths at \(K\). The mean of omitted atoms
meeting their finite cones is bounded by a finite constant times
\(\sum_{\ell>K}(\ell+C)\theta_\ell\to0\). A feasible open path gives a
positive lower bound for each conditioning probability as \(K\)
increases. This passes bounded conditional expectations to the limit;
deterministic parameters follow by parameter limits. Finally, extending
an all-open prehistory gives monotone convergence of every finite
terminal cylinder. A fixed checkpoint restricts only a finite cone for
each terminal coordinate, so the same conditional limit works whenever
the limiting event has positive probability. This proves the last
assertion without a uniform history estimate. \(\square\)

To justify finite endpoints in the stationary application, fix the
number of rows after the checkpoint. Sufficiently far on its permitted
side, every ancestor of a target is permitted, so constrained and
unrestricted fields coincide there. The stationary unrestricted field
has positive open density and is spatially ergodic (Appendix A). It has
infinitely many open sites on that side. On the forbidden side there is
a deterministic unreachable ray. The constrained boundary is therefore
finite. Its event at any fixed location is a finite terminal cylinder,
as required in Section 5.2.

\subsection{Appendix C. Exact error-set boundary for the eroder
comparison}\label{appendix-c.-exact-error-set-boundary-for-the-eroder-comparison}

Gács and Törmä's \(\varepsilon\)-perturbation definition requires that,
for every finite space-time set \(A\), the probability of a violation at
every member of \(A\) is at most \(\varepsilon^{|A|}\) {[}GT22, Section
2{]}. It allows dependence; its restriction is on simultaneous errors.

Choose an admissible positive background \(\theta_\ell=c\ell^{-6}\) with
\(c>0\) small enough for the declared budgets. Start from all-open
sites, so \(H_0=\varnothing\) and the actual rule-violation set at the
first update is exactly \(D_1\). A length-\(k\) atom at origin zero
closes \(k\) consecutive sites, giving

\[
\Pr([0,k-1]\subset D_1)\ge1-e^{-ck^{-6}}.                \tag{C1}
\]

For every fixed \(0<\varepsilon<1\), (C1) eventually exceeds
\(\varepsilon^k\). Thus the common moment class does not satisfy that
finite-error-set hypothesis. At the same time, (3.3) gives summable
spatial pair covariances for this background. Summable pair dependence
cannot substitute for an all-orders error-set condition. This proves the
stated direct-application boundary; it does not assert failure of eroder
stability under this noise.

The independent space-time local-rule choices in {[}SST25,
(1.7)--(1.8){]} give a second precise comparison. Our first-update local
rules share interval atoms across sites, so their law lies outside that
independent-rule set-up. The moment conditions in this paper control the
recovery footprint of those correlated errors.
\end{document}